\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace,longtable}
\DeclareMicrotypeSet[expansion]{papertext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{papertext}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks, linkcolor={red!50!black}, citecolor={blue!50!black}, urlcolor={blue!75!black},
pdftitle={Mahler Measure and the Quadratic Gap for Laurent Maps},pdfauthor={JiaRui Fei},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lip}{Lip}

\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.15em#1}}

\allowdisplaybreaks[2]
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\ri}{\operatorname{relint}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cV}{\mathcal V}
\newcommand{\cH}{\mathcal H}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Mahler measure and the quadratic gap]
{Mahler Measure and the Quadratic Gap\\ for Laurent Maps}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\date{}
\subjclass[2020]{37P05, 11R06, 13F60, 39A36}
\keywords{Mahler measure, degree growth, Laurent phenomenon, linear recurrence, Weyl group}

\begin{document}
\begin{abstract}
Let $F$ be a birational self-map of a torus over $\Q$ with coordinates $x$, logarithmic Jacobian $\pm1$ and integral Laurent iterates in both directions. Write $M_n$ for the logarithmic Mahler measure of the sum of the coordinates of $F^n$. The coordinates satisfy linear recurrences over the fixed field if and only if $\deg F^n$ and $M_n$ are subquadratic along possibly different subsequences. If $F$ preserves a Krull domain $A$ with $\Z[x]\subseteq A\subseteq\Z[x^{\pm1}]$ and $A^\times=\{\pm1\}$, either test suffices and $\deg F^n$ and $1+M_n$ have the same exponential growth rate.

In every dimension the degree grows at most linearly or at least quadratically. In the former case the vertices of the Newton polytopes of the coordinates eventually vary affinely on arithmetic progressions. Both conclusions follow from a theorem on piecewise linear homeomorphisms. When the coordinates satisfy recurrences, some power $F^q$ lifts to a monomial map on a generically finite Galois cover. The reflections in the proof of the gap generate its Galois group, a finite Weyl group. For each nonzero rational function the Mahler measure is linear up to bounded error on
each progression modulo $q$ in each direction. Under the Krull domain hypothesis we obtain a constant term with a power saving.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Let $x_0,x_1$ be independent variables. The relation
$x_{n+1}x_{n-1}=x_n^2+1$ implies $x_{n+1}=Jx_n-x_{n-1}$ with
$J=(x_0^2+x_1^2+1)/(x_0x_1)$. Hone proved that the logarithmic
Mahler measure of $x_n$ grows linearly with an explicit slope and
bounded error \cite[Theorem~2.2]{Hone}. In Example~\ref{ex:constant}
we compute the constant term and relate the slope to an elliptic curve
of conductor $15$.

Can Mahler measure detect a linear recurrence? The polynomials
$(1+x)^N$ have measure zero for all $N\ge1$, and one coordinate
can miss the growth of the others. We show that in any dimension,
degree and measure together detect recurrences for integral Laurent
iterates preserving logarithmic volume up to sign. Often the measure
of the sum of the coordinates at arbitrarily sparse times suffices.

\medskip
\noindent\textbf{The growth criterion.}
Let $x=(x_1,\ldots,x_d)$ be independent variables over $\Q$, $d\ge1$.
Write $K=\Q(x)$ and $L=\Z[x^{\pm1}]=\Z[x_1^{\pm1},\ldots,x_d^{\pm1}]$.
For $f\in K^\times$ its \emph{logarithmic Mahler measure} is
\[ m_x(f)=\int_{\T^d}\log|f(x)|\,d\mu(x),\qquad \T=\{z\in\C:|z|=1\}, \]
where $\mu$ is Haar probability measure. The integral is finite.
We often omit the subscript. Mahler measure is additive on products,
and successive applications of Jensen's formula give $m_x(f)\ge0$
for $0\ne f\in L$.

Let $F$ be a birational self-map of the torus $\Gm^d$ over $\Q$.
Write $\sigma f=f\circ F$ and $K^\sigma$ for the fixed field.
By a \emph{linear recurrence} for $f$ we mean an identity
\[ \sigma^{n+\ell}f=\sum_{i=0}^{\ell-1}c_i\,\sigma^{n+i}f\quad(n\in\Z),\qquad c_i\in K^\sigma,\quad c_0\ne0,\quad \ell\ge1. \]
Equivalently the iterates span a finite-dimensional space over
$K^\sigma$. Let $D_n=\deg F^n$ be the projective degree in the
chart $[1:x_1:\cdots:x_d]$, computed after removal of common factors.
For $f\in K^\times$, $\deg f$ is the larger of the total degrees
of its relatively prime numerator and denominator.

The \emph{logarithmic Jacobian} of a tuple $z$ of $d$ nonzero rational
functions is $\det((x_j/z_i)\partial z_i/\partial x_j)_{i,j}$.
We assume that $F$ preserves $\bigwedge_i d\log x_i$ up to sign,
equivalently that its logarithmic Jacobian is $\pm1$. We also require
\emph{integral Laurent iterates}, meaning $\sigma^n x_i\in L$
for all $i$ and $n\in\Z$.

Write $S=x_1+\cdots+x_d$. By Theorem~\ref{thm:cover}, the coordinates
satisfy linear recurrences over $K^\sigma$ if and only if
\[ \liminf_{|n|\to\infty}\frac{D_n}{n^2}=0 \qquad\text{and}\qquad \liminf_{|n|\to\infty}\frac{m_x(\sigma^n S)}{n^2}=0 . \]
The two subsequences may be disjoint and even run in opposite time directions.

To state the criterion using measure alone, assume there is a
Krull domain $A$ with
\begin{equation}\label{eq:ring}
       \Z[x_1,\ldots,x_d]\subseteq A\subseteq L,\qquad
       \sigma A=A,\qquad A^\times=\{\pm1\}.
\end{equation}
This implies the Laurent property in both directions and applies
to mutation loops in Laurent phenomenon algebras over $\Z$ with
all variables mutable (Corollary~\ref{cor:LP}). We require neither
finite generation nor unique factorization.

We use the sup norm unless otherwise specified. Write $a_n\ll b_n$
or $b_n\gg a_n$ if $a_n\le C b_n$ for a constant $C>0$ and
$a_n\asymp b_n$ if $a_n\ll b_n\ll a_n$. For any $P\in\Z[x]$ involving
every variable, with coefficients of either sign, let $M_n=m_x(\sigma^n P)$.

\begin{maintheorem}\label{thm:main}
Suppose $F$ has logarithmic Jacobian $\pm1$ and satisfies
\eqref{eq:ring}. Exactly one of the following holds.
\begin{enumerate}
\item $F$ has finite order. Both $D_n$ and $M_n$ are periodic.
\item $D_n\asymp |n|$ and $M_n\asymp |n|$ for all sufficiently large $|n|$.
\item $D_n\gg n^2$ and $M_n\gg n^2$ for all sufficiently large $|n|$.
\end{enumerate}
The coordinates satisfy linear recurrences exactly in the first
two cases.
\end{maintheorem}

In case (2) there is a $q>0$ such that for each $0\le a<q$ and
each sign we have $M_{\pm qn+a}=cn+b+O(n^{-\delta})$ as $n\to\infty$,
with $c,\delta>0$. The slope and constant term may depend on the
sign and the residue (Theorems~\ref{thm:slope} and~\ref{thm:constant}).
In case (3), if $\lim D_n^{1/n}>1$, then $M_n\asymp D_n$ as $n\to\infty$
(Proposition~\ref{prop:entropy}). For Somos-4 both the degree and the
measure of the sum of four consecutive terms grow quadratically
(Example~\ref{ex:sharp}).

\medskip
\noindent\textbf{The hypotheses.}
Under \eqref{eq:ring}, the orders of $\sigma^n f$ at height-one primes
of $A$ are bounded for fixed $0\ne f\in A$, since $\sigma$ permutes
these primes and only finitely many contain $f$.

For $(x,y)\mapsto(x^2y,xy)$ the exponent matrix has eigenvalue
$(3+\sqrt5)/2$, so the degrees grow exponentially. The sum has
measure zero, since up to a monomial it is $1+z$ for a nonconstant
monomial $z$. Both exponents in $\sigma^n x=x^{a_n}y^{b_n}$
tend to infinity as $n\to+\infty$. Under \eqref{eq:ring} bounded orders would force
$x,y$ to have order zero at every height-one prime, making both units.

The bound on orders extends to the localization $L$ of $A$
(Section~\ref{subsec:monomials}). The shift $(a,b)\mapsto(b,2b^2/a)$
violates it at $2$. Its first coordinate at time $n$ is
$2^{\binom n2}a^{1-n}b^n$. The degree grows linearly, but the sum has
measure $\binom{n+1}2\log2$ for $n\ge0$.

On the cyclically oriented square with three arrows per side
\cite[Introduction]{Entropy}, label opposite pairs $(ru,u)$ and
$(sv,v)$. The exchange polynomial $(sv)^3+v^3$ at $u$ is reducible,
so Corollary~\ref{cor:LP} does not apply. Mutating the pairs in order
and swapping labels within each pair fixes $r,s$ and gives
$u'=(1+s^3)v^3/(ru)$ and $v'=(1+r^3)(u')^3/(sv)$.
The orders $V_n$ of $\sigma^n v$ at $1+s$ are unbounded, since
$V_0=0$, $V_1=3$ and $V_{n+1}=7V_n-V_{n-1}+3$.

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{The degree gap.}
The \emph{character} $x^\alpha=\prod_i x_i^{\alpha_i}$, $\alpha\in\Z^d$,
has weight $\langle\alpha,v\rangle$ at $v\in\R^d$. For $f\in K^\times$
let $h_f(v)$ be the largest weight in the numerator minus that in the
denominator. The \emph{weight map} $T_F$ has coordinates $h_{F_i}$.
By Lemma~\ref{lem:weights}, $T_{F^n}=T_F^n$ and
$D_n\asymp\Lip(T_F^n)$, where $\Lip$ denotes the Lipschitz constant
in the sup norm. We write $\id$ for the identity map and $I$ for its matrix.

\Needspace{14\baselineskip}
\begin{maintheorem}\label{thm:gap}
Let $T$ be a homeomorphism of $\R^p$, $p\ge1$. Suppose that each
coordinate of $T^j$ is a maximum of finitely many integral linear
forms for every $j\in\Z$. Then exactly one of the following holds.
\begin{enumerate}
\item $T$ has finite order.
\item $\Lip(T^j)\asymp 1+|j|$.
\item $\Lip(T^j)\gg j^2$ for all sufficiently large $|j|$.
\end{enumerate}
In the first two cases there is a positive integer $h_0$ such that,
for each $x\in\R^p$ and residue $r$ modulo $h_0$, the sequence
$T^{h_0n+r}x$ is eventually affine in $n$ in each time direction.
Its first differences are nondecreasing in each coordinate and
change only a bounded number of times, uniformly in $x$ and $r$.
We can choose $h_0$ so that $T^{h_0}$ agrees with an integral
linear map $\id+R$, $R^2=0$, on a neighborhood of some integral point of
$\operatorname{im}R$. If $R=0$ then $T^{h_0}=\id$ everywhere.
\end{maintheorem}

When the degrees grow at most linearly, the vertices of the Newton
polytope of $P\circ F^n$ eventually vary affinely on each progression
modulo a common $h_0$, in both directions and for every nonzero
polynomial $P$ (Corollary~\ref{cor:vertices}).

\medskip
\noindent\textbf{Relation to earlier work.}
Hone conjectured that Mahler and algebraic entropy agree for cluster
maps and for cluster algebras \cite[Conjecture~1.7]{Hone}. For
coefficient-free cluster algebras equality holds for maxima over
mutation words but can fail for a single map \cite[Theorems~A and~B]{Entropy}.
Under \eqref{eq:ring}, Proposition~\ref{prop:entropy} identifies the
\emph{regularized Mahler entropy} $\lim_{n\to\infty}n^{-1}\log(1+M_n)$
with the \emph{algebraic entropy} $\lim_{n\to\infty}n^{-1}\log D_n$.
Taking $P=\prod_i x_i$ gives the same conclusion for the maximum
of the coordinate measures, since these measures are nonnegative.

Zamolodchikov integrability asks for linear recurrences under
alternating mutations \cite{GP,Py}. For symmetrizable affine--finite
$T$-systems the alternating map lifts to a monomial map on a
generically finite Galois cover \cite[Theorems~2.2 and~4.3]{FeiT}.
There the affine components determine the monomial map and the
Cartan matrix describing their interaction determines the Weyl group.

Under the joint criterion we construct such a cover for a power
of $F$ (Theorem~\ref{thm:cover}). In suitable coordinates $(z,t)$ the
lift fixes $z$ and multiplies each $t_i$ by a monomial in $z$. The limiting velocities of the
weight map determine a chamber whose facet reflections generate
the Galois group (Theorem~\ref{thm:galois}). A function $f\in K^\times$
satisfies a recurrence precisely when its pullback is Laurent in $t$
over $\Q(z)$, or equivalently when infinitely many $\sigma^n f$ are
regular on a common nonempty open set (Corollary~\ref{cor:rational}).

For bimeromorphic maps of compact K\"ahler surfaces of first dynamical
degree one, Diller and Favre obtained the alternatives of bounded,
linear and quadratic growth \cite[Theorem~0.2]{DF}. In arbitrary
dimension over a field of characteristic zero, Cantat and Xie showed
that bounded degrees along an infinite subsequence imply bounded
degrees for all positive iterates of a birational map \cite[Theorem~B]{CX}.
For dominant rational self-maps of projective space, Hu gave a
polynomial upper bound if $\lim_{n\to\infty}D_n^{1/n}=1$
\cite[Corollary~1.2]{Hu}. Can computed degrees for a class of
homogeneous quadratic recurrences by tropical methods
\cite[Theorem~1]{Can}. Our lower bound requires no assumption on
the dynamical degree.

\medskip
\noindent\textbf{Outline of the proof.}
For degrees subquadratic along a subsequence, Theorem~\ref{thm:gap}
gives a linear bound and a power of $T_F$ acting by a shear near
a fixed weight. Mahler measure controls the leading coefficients
there. The degree bound forces the formal series defining the cover
to terminate (Sections~\ref{sec:weights} and~\ref{sec:cover}).

Under \eqref{eq:ring}, boundary divisors bound the degree over a
field of invariant monomials in terms of Mahler measure. We recover
the full degree bound by specialization over finite fields and
norms on the cover (Sections~\ref{sec:boundary} and~\ref{sec:parameters}).
Section~\ref{sec:slope} gives the slope formula. We prove
Theorem~\ref{thm:gap} independently in Sections~\ref{sec:gap}--\ref{sec:open}.
In Section~\ref{sec:galois} we identify the Galois group and use
its action to determine the constant term.

\Needspace{9\baselineskip}
\section{Weights and projective degrees}\label{sec:weights}

\subsection{Leading forms and degree}
We work over an arbitrary field in this subsection.
For the weight identity below we adapt the proof of
\cite[Lemma~4.1]{FeiT}. For the degree formula in the cluster setting
see \cite[Lemma~2.1]{Entropy}.

For a nonzero Laurent polynomial $f=\sum_\alpha c_\alpha x^\alpha$
write $\supp f=\{\alpha:c_\alpha\ne0\}$
and $h_f(w)=\max_{\alpha\in\supp f}\langle\alpha,w\rangle$
for the maximum weight of $f$ at a real weight vector $w$.
The convex hull of $\supp f$ is the \emph{Newton polytope} of $f$,
and $h_f$ is its support function.
The sum of the terms of maximum weight is the \emph{leading form}.
The product of two nonzero leading forms is nonzero, so
$h_{f_1 f_2}=h_{f_1}+h_{f_2}$.
For a quotient of nonzero Laurent polynomials we subtract their
weights and divide their leading forms. Multiplicativity makes both
definitions independent of the presentation.
For a tuple $G=(G_1,\ldots,G_m)$ in $m$ variables write
$T_G=(h_{G_1},\ldots,h_{G_m})$ for its weight map.

\begin{lemma}\label{lem:weights}
Let $G$ be a rational map between tori of the same dimension $m$
with logarithmic Jacobian $\pm1$.
Then $h_{f\circ G}=h_f\circ T_G$ for every nonzero rational
function $f$. If $G$ is birational, $T_G$ is a homeomorphism.
If the coordinates of $G$ are Laurent polynomials, then
\begin{equation}\label{eq:degree-weight}
  \deg_{\mathbb P^m}G
   =\max(0,\max_i h_{G_i}(\one))
       +\sum_{a=1}^{m}\max(0,\max_i h_{G_i}(-e_a))
   \asymp_m \Lip(T_G),
\end{equation}
where $\one=(1,\ldots,1)$ and the $e_a$ are the standard basis vectors.
\end{lemma}

\begin{proof}
For generic $w$, the numerator and denominator of each $G_i$ have
unique terms of maximum weight. Their quotient is the \emph{leading
monomial} of $G_i$, including its coefficient. Let $N$ have the
corresponding exponent vectors as rows. For a Laurent polynomial
$P$ with unique leading exponent $\beta$, the difference
$x_a P_{x_a}/P-\beta_a$ vanishes or has strictly negative weight.
Thus the matrix of logarithmic derivatives of $G$ equals $N$ up
to terms of strictly negative weight. Taking the determinant gives
$\det N=\pm1$ in the ground field, so $N$ is nonsingular over
$\R$ even in positive characteristic. There are only finitely many
such $N$. Thus for generic $w$ the numerator and denominator of $f$
have unique highest terms at $Nw$. Substitution of leading monomials
computes both weights. Continuity gives the identity for all $w$.
If $G$ is birational, applying the identity to the coordinates
of $G^{-1}$ and then
interchanging $G$ and $G^{-1}$ gives $T_G^{-1}=T_{G^{-1}}$.

The least common monomial denominator of $[1:G_1:\cdots:G_m]$ has
degree equal to the sum over $a$ in \eqref{eq:degree-weight}. After
we clear it, the first entry is a monomial and each variable is
absent from some term.
Homogenization to the largest total degree introduces no common
factor either. This proves the equality. Every exponent entry
is the difference of two nonnegative integers bounded by the degree,
one from a cleared coordinate and one from the denominator.
The matrix norm on each piece is therefore at most $m$ times
the degree. Subdividing line segments gives
$\Lip(T_G)\le m\deg_{\mathbb P^m}G$. Conversely each term in the degree formula is at
most $\Lip(T_G)$.
\end{proof}

\begin{corollary}\label{cor:laurent}
Let $F$ be a birational torus map over any field with logarithmic
Jacobian $\pm1$ and Laurent iterates in both directions.
The projective degrees $\Delta_j=\deg F^j$ are periodic,
comparable to $1+|j|$, or bounded below by $cj^2$ for some $c>0$
and all large $|j|$. In the first two cases, on each progression
modulo a suitable positive integer, they have nondecreasing first
differences and are eventually affine in each time direction.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:weights}, $T=T_F$ satisfies the hypotheses of
Theorem~\ref{thm:gap}, with $T^j=T_{F^j}$ and $\Delta_j\asymp\Lip(T^j)$.
Formula \eqref{eq:degree-weight} gives periodic degrees if $T$
has finite order. For the last assertion apply the theorem at
$\one$ and $-e_i$, since nondecreasing differences and affine
tails persist under finite maxima and sums.
\end{proof}

\subsection{Logarithmic derivatives}

We work over $\C$. We use the \emph{Euler derivations}
$\partial_i^\times=x_i\partial/\partial x_i$ to bound cancellation
in sums, here and in Section~\ref{sec:slope}.

\begin{lemma}\label{lem:euler}
Let $D$ be a linear combination of the Euler derivations with
constant coefficients. Write $\log^+a=\log\max(1,a)$.
For $0\ne H\in\C(x)$ and $N\ge\max(1,\deg H)$,
\begin{equation}\label{eq:euler}
 \int_{\T^d}\left|\frac{DH}{H}\right|^{1/2}\,d\mu\ll_D\sqrt N,\qquad
 \int_{\T^d}\log^+\left|\frac{DH}{NH}\right|\,d\mu\ll_D 1 .
\end{equation}
\end{lemma}

\begin{proof}
The second estimate follows from $\log^+a\ll\sqrt a$.
By subadditivity of the square root we may take $D=\partial_i^\times$
and $H$ polynomial. On almost every circle in $v=x_i$, factorization
writes the logarithmic derivative as a sum of at most $N$ terms
$v/(v-\alpha)$. For $|\alpha|\le1$ this is $(1-\alpha\bar v)^{-1}$,
and for $|\alpha|>1$ it is $1-(1-v/\alpha)^{-1}$. Thus for each group
we need to estimate a sum
\[ A(\zeta)=\sum_{j=1}^m(1-\beta_j\zeta)^{-1},\qquad |\beta_j|\le1 . \]
For $m>0$ the real part of $A$ is positive in the open disk.
There $|A|^{1/2}\le\sqrt2\,\operatorname{Re}\sqrt A$ for the principal
square root. The mean value property and Fatou's lemma bound the
circle mean of $|A|^{1/2}$ by $\sqrt{2m}$. This proves the first
estimate after integration in the other variables.
\end{proof}

\begin{lemma}\label{lem:log-weight}
Let $G$ be birational with logarithmic Jacobian $\pm1$ and write
$\log|G|=(\log|G_i|)_i$. For every $f\in K^\times$ we have
\[ \int_{\T^d}\big|\log|f\circ G|-h_f(\log|G|)\big|\,d\mu\ll_f\log(2+\deg G). \]
If $G$ has integral Laurent coordinates and $P\in\Z[x]$ involves
every variable, then
\begin{equation}\label{eq:coord-mean}
 \max_i m(G_i)\le m(P\circ G)+O_P\big(\log(2+\deg G)\big).
\end{equation}
\end{lemma}

\begin{proof}
By subtraction it suffices to prove the first estimate for a
polynomial $P\ne0$. Write $D=\deg G$.

Let $J$ be the matrix of logarithmic derivatives of $G$.
For fixed $0\ne B\in\C(x)$ the chain rule gives
\[ ((\partial_i^\times B/B)\circ G)_i=(J^{\mathsf T})^{-1}\big(\partial_i^\times(B\circ G)/(B\circ G)\big)_i . \]
Since $\deg(B\circ G)\ll_B D$, Lemma~\ref{lem:euler} bounds
$\int\log^+|u|\,d\mu$ by $O_B(\log(2+D))$ for each entry $u$ of $J$
or of the column on the right. The bound persists under fixed sums
and products, so it holds on the left by cofactors and $\det J=\pm1$.

Choose a linear combination $E$ of the $\partial_i^\times$ with
distinct eigenvalues on the $s$ monomials of $P$, nonzero except
on constants. Apply the bound with $B=E^jP$ for $0\le j<s-1$.
Multiplying successive ratios gives it for
$((E^kP)/P)\circ G$ for $0\le k<s$. Vandermonde inversion gives
the same bound for $(x^\alpha\circ G)/(P\circ G)$ whenever
$\alpha\in\supp P$. Taking the maximum bounds the integral of the
positive part of $h_P(\log|G|)-\log|P\circ G|$. The opposite
difference is at most the logarithm of the sum of the absolute
coefficients of $P$, proving the estimate.

Under the additional hypotheses $m(G_i)\ge0$ for each $i$.
Choosing $\alpha\in\supp P$ with $\alpha_i>0$ gives
$m(G_i)\le\sum_j\alpha_j m(G_j)\le\int h_P(\log|G|)\,d\mu$.
This proves \eqref{eq:coord-mean}.
\end{proof}

\section{Linear recurrences and a finite cover}\label{sec:cover}

Here $F$ is birational over $\Q$, preserves logarithmic volume
up to sign and has integral Laurent iterates in both directions.
We do not assume \eqref{eq:ring}. Theorem~\ref{thm:gap} turns
the degree condition into a linear bound. We use the measure
condition to control the coefficients of the leading monomials.
These monomials determine the map on the cover.

\Needspace{16\baselineskip}
\begin{theorem}\label{thm:cover}
For $P\in\Z[x]$ involving every variable write $M_n=m_x(\sigma^n P)$.
The following conditions are equivalent.
\begin{enumerate}
\item Each $x_i$ satisfies a linear recurrence over $K^\sigma$.
\item We have $\liminf_{|n|\to\infty}D_n/n^2=0$ and
$\liminf_{|n|\to\infty}M_n/n^2=0$.
\item We have $D_n+M_n=O(1+|n|)$.
\end{enumerate}
If the degrees are $O(1+|n|)$ and \textup{(1)} fails, then
$M_n\asymp n^2$ for all sufficiently large $|n|$.

When \textup{(1)} holds, there are integers $q>0$ and $r\ge0$
with $2r\le d$, an injective integral map $B:\Z^r\to\Z^{d-r}$
and a dominant rational map $\Phi$ from a torus with coordinates
$(z,t)$ to the input torus such that
\begin{equation}\label{eq:shear-cover}
       F^q\circ\Phi=\Phi\circ\Lambda,\qquad
       \Lambda(z,t)=(z,t z^B).
\end{equation}
Here $z$ has $d-r$ entries and $t$ has $r$ entries. We use
$z^B=(z^{B_1},\ldots,z^{B_r})$ for the tuple of monomials
given by the columns of $B$, and multiply tuples componentwise. The extension
$\Q(z,t)/\Phi^*K$ is finite Galois and $\Phi$ has logarithmic
Jacobian $\pm1$. Each $x_i\circ\Phi$ is Laurent
in $t$ over $\Q(z)$.

There exists an integral weight on $(z,t)$ vanishing on $z$
for which the leading monomials of $\Phi$ give a unimodular
monomial map $M$ with coefficients one. At this weight, $f\circ\Phi$
and $f\circ M$ have the same leading form for every nonzero Laurent
polynomial $f$ in $x$.
\end{theorem}

The degree subsequence in (2) gives a linear bound by
Corollary~\ref{cor:laurent}. The measure subsequence rules out
quadratic growth in the logarithms of the leading coefficients.

\begin{example}\label{ex:first}
For the shift $F(x_0,x_1)=(x_1,(x_1^2+1)/x_0)$ of the
introduction, the roots of the linear recurrence are $z,z^{-1}$
with $z+z^{-1}=J$. Write $x_j=z^j t+z^{-j}t'$.
The identity $x_{j+1}x_{j-1}-x_j^2=1$ gives
$tt'(z-z^{-1})^2=1$. Using the parametrization of
\cite[Example~2.1]{FeiT} for a single shift gives \eqref{eq:shear-cover}
with $q=1$,
\[ x_j=z^j t+\frac{z^{-j}t^{-1}}{(z-z^{-1})^2},\qquad \Phi=(x_0,x_1),\qquad \Lambda(z,t)=(z,zt). \]
In fact $t=(x_1-z^{-1}x_0)/(z-z^{-1})$, so adjoining $z$ suffices.
The involution $(z,t)\mapsto(z^{-1},t')$ fixes $x_0,x_1$,
so the extension is quadratic.
Giving $t$ weight one and $z$ weight zero singles out
$M(z,t)=(t,zt)$. In the proof below we will construct $\Phi$
starting with the leading monomials, before we know a recurrence.
\end{example}

\subsection{A fixed weight and its leading coefficients}

Suppose $D_n=O(1+|n|)$. By Theorem~\ref{thm:gap} applied to
$T_F$, there is a power $G=F^q$, $q>0$, whose weight map agrees
with $I+R$ near a fixed integral weight $w\in\operatorname{im}R$,
where $R^2=0$. If $R=0$, then $T_G=\id$ and $G$ is a diagonal
scaling. In every case each $G_i$ has a unique term of largest
$w$-weight. Indeed a tie between distinct exponents would prevent
linearity near $w$.

The leading monomials have exponent matrix $I+R$. Their substitution
preserves weights and sends distinct highest terms to distinct terms,
as one sees by clearing monomial denominators. Thus the leading
substitution of $G^j$ is the $j$th power of that of $G$, also for
$j<0$ by applying the same argument to $G\circ G^{-1}$.

Write $c=(c_i)_i$ for the leading coefficients of $G$ and
$v_j$ for the vector of logarithms of the absolute values of
the leading coefficients of $G^j$. The recursion
$v_{j+1}=v_1+(I+R)v_j$ gives
\begin{equation}\label{eq:quadratic-scalar}
              v_j=jv_1+\binom j2 Rv_1\qquad(j\in\Z).
\end{equation}
All entries of $v_j$ are nonnegative by integrality.
If $Rv_1=0$, using $j=-1$ gives $v_1=0$, so the $c_i$ are signs.
The fourth power then has leading coefficients one, since
$\sum_{j=0}^3(I+R)^j=4I+6R$ has even entries.

\begin{lemma}\label{lem:large-scalar}
If $Rv_1\ne0$, then $M_n\asymp n^2$ for all sufficiently large $|n|$.
\end{lemma}

\begin{proof}
Some entry of $Rv_1$ is positive. For the corresponding $i$,
Jensen's formula gives $m_x(\sigma^{qj}x_i)\ge(v_j)_i$.
For $w=0$ the coordinate is a single monomial and equality holds.
Otherwise a unimodular monomial change makes the primitive vector
on the ray of $w$ a coordinate weight. The leading coefficient in
this variable is a monomial times the leading coefficient at $w$.

For any integral Laurent polynomial $H\ne0$ of degree $D$ we have
\begin{equation}\label{eq:shift-mean}
           m_x(\sigma^a H)\le m_x(H)+O_{F,a}(D)
                 \qquad(a\in\Z\text{ fixed}).
\end{equation}
The sum of the absolute coefficients is at most
$\exp(m_x(H)+O_d(D))$ by Mahler's coefficient inequality
\cite[(4)]{Mahler}, in the form \cite[(2.5)]{Entropy}. Each absolute exponent is at most $D$.
On substituting $F^a$ we need only add
$D\sum_i|\log|(F^a)_i||$ to the logarithmic bound, and this
function has integral $O_{F,a}(D)$.

Choose $0\le a<q$ with $n+a=qj$. Applying \eqref{eq:shift-mean}
to $H=\sigma^n x_i$ and using \eqref{eq:coord-mean}, we obtain
\[ (v_j)_i\le m_x(\sigma^n x_i)+O(1+|n|)\le M_n+O(1+|n|). \]
This gives the lower bound. The upper bound follows by summing
\eqref{eq:shift-mean} for $H=\sigma^l P$ and $a=\pm1$, since
$\deg(\sigma^l P)\le (\deg P)D_l$.
\end{proof}

If $M_n$ is subquadratic along a subsequence, we may thus replace
$q$ by $4q$ and $R$ by $4R$ to make every leading coefficient one.
For $R=0$ this gives $G=\id$.

\subsection{A formal substitution with finite support}

Let $G$ be a birational map in $m$ variables $X$ over a field
$\mathbb F$ of arbitrary characteristic. Suppose its iterates $G^j$
are Laurent of degree $O(1+|j|)$ for $j\in\Z$. Let $R$ be an integral
matrix of rank $r>0$ with $R^2=0$. Assume that at some integral weight
$w\in\operatorname{im}R$ the leading monomials of $G$ have coefficient
one and exponent matrix $I+R$.

Choose a basis of the weight lattice whose last $r$ vectors form
a basis of $(\operatorname{im}R)\cap\Z^m$. Write $X=M(z,t)$ for
the unimodular monomial change to the dual characters, with $r$
variables in $t$. The $z$ variables have weight zero. Since $R$
takes values in the last $r$ weight directions and kills them,
in this chart the leading substitution is
\[ \Lambda(z,t)=(z,t z^B),\qquad B\gamma=\sum_{i=1}^r\gamma_i B_i,\quad B_1,\ldots,B_r\in\Z^{m-r} \]
with $B$ injective. The Laurent property is required only in
the original coordinates $X$.

We adapt the construction of the cover in \cite[\S\S2--3]{FeiT},
including the arguments for the splitting field and the logarithmic
Jacobian. In Section~\ref{sec:parameters} the support estimate below
gives a uniform bound on the degree of the cover for specializations
over finite fields.

\begin{lemma}\label{lem:formal}
There is a dominant rational map $\Phi$ from the $(z,t)$-torus
to the $X$-torus such that $G\Phi=\Phi\Lambda$ and the leading
substitution of $\Phi$ is $M$. If $f\ne0$ is rational and
$f_j=f\circ G^j$ is Laurent in $X$ for every $j\in\Z$, then
\[ f\circ\Phi=\sum_\gamma b_\gamma(z)t^\gamma,\qquad b_\gamma(z)\in\mathbb F(z), \]
with finite support. If the absolute exponents of $f_j\circ M$
are bounded by $C(j+1)$ for $j\ge0$, then $\norm{B\gamma}_\infty\le C$
whenever $b_\gamma\ne0$.

The map $\Phi$ is unique among solutions with leading substitution
$M$ whose coordinate denominators in $\mathbb F(z)[t^{\pm1}]$ each
have a unique $t$ exponent of maximum weight.
\end{lemma}

\Needspace{5\baselineskip}
\begin{proof}
For a tuple $M$ we write $M^\beta=\prod_j M_j^{\beta_j}$.
If $\alpha_i$ is the $i$th row of $I+R$, then
$M^{\alpha_i}=M_i\circ\Lambda$.
Define the \emph{grade} of $t^\gamma$ to be the negative of its
$w$-weight. For every term $X^\beta$ of $G_i$ other than
$X^{\alpha_i}$, the monomial $M^{\beta-\alpha_i}$ has positive
grade. Let $\Sigma\subset\Z^r$ be the additive monoid generated
by their $t$ exponents over all $i$. Only finitely many elements
of $\Sigma$ have grade below any fixed bound.

We work with formal sums in $t$ over $\mathbb F(z)$ having
finitely many terms below each grade. These form a domain by
multiplication of the parts of least grade. Seek
\[ \Phi_i=M_i \Psi_i,\qquad \Psi=1+\sum_{0\ne\gamma\in\Sigma}c_\gamma(z)t^\gamma,\qquad c_\gamma(z)\in\mathbb F(z)^m , \]
where $1$ denotes the tuple of ones. If $G_i=\sum_\beta a_{i,\beta}X^\beta$,
division by $M_i\circ\Lambda$ gives the equations
\[ \Psi_i\circ\Lambda=\Psi^{\alpha_i}+\sum_{\beta\ne\alpha_i}a_{i,\beta}M^{\beta-\alpha_i} \Psi^\beta . \]
Negative powers of the $\Psi_i$ are expanded by geometric series.
At exponent $\gamma\ne0$ the new coefficient enters the right
side only through $(I+R)c_\gamma$, by positivity of the other
grades. Thus
\[ \big((z^{B\gamma}-1)I-R\big)c_\gamma=d_\gamma , \]
where $d_\gamma$ depends only on smaller grades. This determines
$c_\gamma$ since $R^2=0$ and $z^{B\gamma}\ne1$.

The same comparison at a first difference proves uniqueness even
without restricting the correction exponents to $\Sigma$. For
a rational solution as in the lemma the numerator of each coordinate
also has a unique leading $t$ exponent, since the leading quotient
is a monomial. Factoring the leading terms and expanding the
denominators gives just such a formal solution.

The parts of least grade in $f\circ\Phi$ and $f\circ M$ agree
for every nonzero Laurent polynomial $f$. We therefore obtain a
field embedding into the fraction field of the formal sums.
As substitution by $\Lambda$ preserves grade and is invertible,
$G\Phi=\Phi\Lambda$ gives the identity for negative iterates too.

For some $C$ the exponent bound in the lemma holds, since
$\deg(f_j)\le\deg(f)\deg(G^j)$ bounds the absolute exponents
of $f_j$ and $M$ is fixed. Expand $f\circ\Phi$ as in
the statement, allowing infinitely many terms for now. In $f_j\circ\Phi$
the coefficient of $t^\gamma$ is $z^{jB\gamma}b_\gamma(z)$.
For $b_\gamma\ne0$ and any signed coordinate vector $v=\pm e_i$
of the $z$ variables its maximum weight is
$j\langle v,B\gamma\rangle+h_{b_\gamma}(v)$.

We now substitute $M_i\Psi_i$ for $X_i$ in $f_j$.
Let $g$ be the least grade of $f\circ\Phi$. Since $\Lambda$ preserves
grade, $f_j\circ\Phi=(f\circ\Phi)\circ\Lambda^j$ and hence
$f_j\circ M$ have least grade $g$ for every $j$.
Let $\ell$ be the grade of $t^\gamma$ minus $g$. A term
$z^\alpha t^\beta$ of $f_j\circ M$ can contribute only if
$\gamma-\beta\in\Sigma$ has grade at most $\ell$.
Each contribution uses at most $\ell$ nonconstant terms of the
$\Psi_i$, all from the finite list of terms of grades $1$ through $\ell$.
Since the binomial coefficients are scalars, removing $z^\alpha$
leaves contributions of weight bounded above independently of $j$.
As $|\alpha_i|\le C(j+1)$, we obtain
\[ j\langle v,B\gamma\rangle+h_{b_\gamma}(v)\le C(j+1)+O_\gamma(1). \]
Dividing by $j$ and using both signs gives $\norm{B\gamma}_\infty\le C$.
Injectivity of $B$ leaves only finitely many $\gamma$.
Taking $f=X_i$ proves rationality of $\Phi$, and the field embedding
gives dominance.
\end{proof}

\subsection{Recurrence polynomials}

For a nonzero two-sided sequence over a field, a \emph{recurrence
polynomial} is a nonzero polynomial in the shift operator that
annihilates the sequence. When one exists, the monic polynomial
of least degree is unique and has nonzero constant term. At
\emph{step $q$} we use the subsequence with indices $qn$, $n\in\Z$.
We will recover the function field of the cover from the roots of
the minimal recurrence polynomials of the coordinates at step $q$.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:hankel}
Suppose $U_n=\sum_{i=1}^s c_i\lambda_i^n$ for $n\in\Z$, with
nonzero coefficients and distinct nonzero ratios in an extension
of a field $K_0$. If $U_n\in K_0$ for all $n$, the minimal monic
recurrence polynomial is $\prod_i(T-\lambda_i)$ over $K_0$.
If all $U_n$ lie in a Noetherian subring $D$ of $K_0$, then
$\lambda_i$ and $\lambda_i^{-1}$ are integral over $D$.
\end{lemma}

\begin{proof}
The Hankel matrix $H=(U_{i+j})_{0\le i,j<s}$ is the product
of the Vandermonde matrix, the diagonal matrix of the $c_i$ and the
transpose of the Vandermonde matrix. Hence $H$ is invertible. The
polynomial $\prod_i(T-\lambda_i)$ annihilates the sequence. Its
lower coefficients are uniquely determined over $K_0$ by the first
$s$ recurrence equations, and invertibility excludes a smaller order.
Inverting the Vandermonde system expresses each $\lambda_i^n$
as a fixed linear combination of $U_n,\ldots,U_{n+s-1}$. Thus
$D[\lambda_i,\lambda_i^{-1}]$ is contained in a finitely generated
$D$-module in the extension field, hence is itself module-finite.
\end{proof}

For our orbits, a recurrence at step $q$ over $K$ gives a
recurrence at step one over $K^\sigma$. Indeed for
$U_n=\sigma^n f$ apply $\sigma^a$ to the step $q$ recurrence,
including the coefficients, for $0\le a<q$. The product of the
resulting polynomials in the shift by $q$ annihilates the full
sequence. Its minimal monic recurrence polynomial at step one
is fixed by $\sigma$, since translating the coefficients gives
a monic recurrence of the same order for the shifted sequence.

\begin{lemma}\label{lem:split}
In Lemma~\ref{lem:formal} identify $\mathbb F(X)$ with its image
under $\Phi^*$. Then $\mathbb F(z,t)$ is the splitting field over
$\mathbb F(X)$ of the minimal recurrence polynomials of the $m$
coordinate sequences of $G$. If each $X_j\circ\Phi$ has at most $s$
terms in $t$, the extension has degree at most $(s!)^m$. Each
$z^{B_i}$ and its inverse are integral over $\mathbb F[X^{\pm1}]$.
\end{lemma}

\begin{proof}
For an original coordinate $X_j$ the ratios are $z^{B\gamma}$ for the
nonzero terms of $X_j\circ\Phi$. They are distinct, since $B$ is
injective. Over the field generated by these roots the Vandermonde system
recovers every summand $b_\gamma(z)t^\gamma$ from the first terms of the
sequence. In particular it recovers $M_j(z,t)$, since this monomial alone
occurs in the least grade. These $m$ monomials generate $\mathbb F(z,t)$
by unimodularity. This proves the splitting field assertion and gives the
degree bound by adjoining the roots of the $m$ separable polynomials
successively. The $t$ exponents of the $M_j$ generate $\Z^r$, so each
$z^{B_i}$ is a product of integral powers of the roots. By
Lemma~\ref{lem:hankel} in $\mathbb F[X^{\pm1}]$ all the roots and
their inverses are integral.
\end{proof}

\subsection{Proof of the joint criterion}

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Assume (1). Choose a common denominator $D\in\Z[x]\setminus\{0\}$
for the companion matrices of the coordinate sequences, their
inverses and the initial vectors, with numerators in $\Z[x]$.
With denominator $D^{1+|n|}$ the coordinates of $F^n$ have numerators
of degree $O(1+|n|)$ and coefficient $\ell^1$ norm at most $C^{1+|n|}$
for a fixed $C$, by submultiplicativity of this norm.
Homogenization gives $D_n=O(1+|n|)$. Substitution in $P$ gives
the same numerator bounds with a possibly larger $C$ and denominator
$D^{(1+|n|)\deg P}$. Since $m_x(D)\ge0$, the logarithm of the
numerator norm bounds $M_n$ from above. This proves (3), hence (2).

Assume (2). By Corollary~\ref{cor:laurent} we have
$D_n=O(1+|n|)$. By Lemma~\ref{lem:large-scalar} and
\eqref{eq:quadratic-scalar}, we may choose $G=F^q$ with leading
coefficients one. For $R=0$ we take $\Phi=M=\id$ and $r=0$.
Otherwise apply Lemmas~\ref{lem:formal} and~\ref{lem:split} with
$X=x$. They give \eqref{eq:shear-cover}, the assertions on leading
terms and the Galois extension. Expanding $x_i\circ\Phi$ in $t$
gives a recurrence for $x_i$ at step $q$ over $K$, hence at step
one over $K^\sigma$. This proves (1). The same argument shows that
if $D_n=O(1+|n|)$ and (1) fails, then $Rv_1\ne0$ and
Lemma~\ref{lem:large-scalar} applies.

Let $J_\Phi$ be the logarithmic Jacobian of $\Phi$.
Write $\Phi_i=M_i(1+u_i)$, where each nonzero $u_i$ has negative
weight. Euler derivatives do not increase weight, so the matrix
of logarithmic derivatives has constant part the exponent matrix
of $M$ and all remaining terms have negative weight. Thus $J_\Phi$
has leading form $\pm1$. The chain rule in
\eqref{eq:shear-cover} gives $J_\Phi\circ\Lambda^2=J_\Phi$.
Over $\Q(z)$ every rational function in $t$ fixed by $\Lambda^2$
belongs to $\Q(z)$. Indeed, a nonunit irreducible Laurent factor
of its numerator or denominator would have finite orbit up to
associates. If a positive power of $\Lambda$ returns a factor
to an associate, the monomial factor of the associate is trivial
since the support is unchanged. Comparing two exponents
$\gamma,\gamma'$ would then give $z^{jB(\gamma-\gamma')}=1$
for some $j>0$, contrary to injectivity of $B$. This leaves
only a monomial times a scalar, and invariance forces its
$t$ exponent to vanish. Hence $J_\Phi$ equals its leading form
and is a sign.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Which rational functions satisfy a recurrence?}

For affine--finite $T$-systems the criterion in
\cite[Proposition~3.2]{FeiT} requires regularity on a common open set
at every nonnegative time. Here infinitely many times suffice.

\begin{corollary}\label{cor:rational}
Assume the coordinates satisfy linear recurrences and let $q,\Phi$
be as in Theorem~\ref{thm:cover}. For $f\in K^\times$ the following
conditions are equivalent.
\begin{enumerate}
\item $f$ satisfies a linear recurrence over $K^\sigma$.
\item There is a nonempty Zariski open subset of the input torus
on which $\sigma^n f$ is regular for infinitely many integers $n$.
\item $f\circ\Phi\in\Q(z)[t^{\pm1}]$.
\end{enumerate}
In particular, \textup{(1)} holds if $\sigma^n f$ is a Laurent
polynomial over $\Q$ for infinitely many integers $n$.
\end{corollary}

\begin{proof}
Suppose (3) holds and write $f\circ\Phi=\sum_\gamma b_\gamma(z)t^\gamma$.
By \eqref{eq:shear-cover},
\begin{equation}\label{eq:rat-expansion}
 (\sigma^{qj}f)\circ\Phi
     =\sum_\gamma b_\gamma(z)t^\gamma(z^{B\gamma})^j .
\end{equation}
Lemma~\ref{lem:hankel} gives a recurrence at step $q$ over $K$,
hence (1) by passage to step one. In turn (1) gives a common
open set for all iterates by excluding the poles of the initial
terms, the coefficients and $1/c_0$.

Assume (2). Shrink the open set to $D\ne0$ for some nonzero
$D\in\Q[x^{\pm1}]$. For some residue $a$ modulo $q$ we have
$\sigma^{qj+a}f\in\Q[x^{\pm1},D^{-1}]$ for infinitely many $j$.
Thus for these $j$ the functions $\sigma^{qj}f$ belong to the
finitely generated algebra $\sigma^{-a}(\Q[x^{\pm1},D^{-1}])$.
After pullback by $\Phi$, only the denominator factors of its
generators can occur in $\Q(z)[t^{\pm1}]$. Yet any irreducible
factor of the reduced denominator of $f\circ\Phi$ would give
distinct factors up to associates in $(f\circ\Phi)\circ\Lambda^j$,
as in the proof of Theorem~\ref{thm:cover}. This proves (3).
\end{proof}

\section{Boundary divisors and Mahler measure}\label{sec:boundary}

We now assume \eqref{eq:ring}. We choose monomials fixed by a
power of $F$ and regard them as scalars. Proposition~\ref{prop:measurement}
bounds the resulting degree by Mahler measure.

\subsection{Invariant monomials}\label{subsec:monomials}
For a height-one prime $\mathfrak p$ of $A$
let $\nu_{\mathfrak p}$ be the normalized order of the discrete valuation
ring $A_{\mathfrak p}$. Recall that $A$ is the intersection of these rings
in $K$ and that each $f\in K^\times$ has only finitely many
nonzero orders. Its \emph{divisor} is the finite sum
$\sum_{\mathfrak p}\nu_{\mathfrak p}(f)\mathfrak p$. Two functions with the same divisor have a
unit as their ratio. We call $\mathfrak p$ a \emph{boundary prime} if it contains some
$x_i$. There are finitely many boundary primes. We have
\[ \nu_{\sigma\mathfrak p}(\sigma f)=\nu_{\mathfrak p}(f),\qquad A[x_1^{-1},\ldots,x_d^{-1}]=L. \]
Thus the other height-one primes of $A$ correspond to prime
elements of $L$ up to associates, with the same orders. In
particular, for $0\ne f\in A$ the multiplicities of all prime
factors of $\sigma^n f$ in $L$ are bounded by the largest order
in the divisor of $f$, or by zero if $f$ is a unit.

Let $\mathcal B$ be the set of boundary primes with infinite
$\sigma$-orbit. For $\mathfrak p\in\mathcal B$ write
$v_{\mathfrak p}=(\nu_{\mathfrak p}(x_i))_i$ and let
\[ V=\spn_\R\{v_{\mathfrak p}:\mathfrak p\in\mathcal B\},\qquad p=\dim V,\qquad E=V^\perp\cap\Z^d. \]
Choose $h>0$ such that $\tau=\sigma^h$ fixes every periodic
boundary prime and $\tau^j\mathfrak p$ is off the boundary for
$\mathfrak p\in\mathcal B$ and $j\ne0$. This is possible by
finiteness of the boundary. If $\alpha\in E$, the divisor of
$x^\alpha$ is supported on the periodic boundary primes. Hence
$\tau x^\alpha/x^\alpha$ is a unit of $A$, so is $\pm1$.
Doubling $h$, we may assume that $\tau$ fixes all these monomials.
If $p=0$, then $F^h=\id$. Assume henceforth that $p>0$.

More generally, if $\langle\alpha,v_{\mathfrak p}\rangle\ge0$ for
all $\mathfrak p\in\mathcal B$, the only possible poles of
$\tau^j x^\alpha$ on $A$ are at periodic boundary primes.
Thus $\tau^j x^\alpha\in L$ for every $j\in\Z$.

Since $E$ is saturated, a basis of $E$ extends to a basis of $\Z^d$.
Write $y=(y_1,\ldots,y_{d-p})$ for the characters of a basis of $E$.
We can choose the remaining characters $u=(u_1,\ldots,u_p)$ so that
\begin{equation}\label{eq:positive-basis}
 u_i=x^{\beta_i},\qquad \langle\beta_i,v_{\mathfrak p}\rangle>0
             \quad(1\le i\le p,\ \mathfrak p\in\mathcal B).
\end{equation}
In fact the class of $(1,\ldots,1)$ in $\Z^d/E$ pairs positively
with every $v_{\mathfrak p}$. Take the primitive vector on this ray, extend
it to a basis, and add sufficiently large positive multiples of
the first vector to the others. Lifting the resulting basis gives
the $\beta_i$.

In the coordinates $(y,u)$ write $F^h(y,u)=(y,G(u))$. Over
$k=\Q(y)$ the map $G$ has logarithmic Jacobian $\pm1$ by the
chain rule. By \eqref{eq:positive-basis}, each $G^j$ has
coordinates in $\Z[y^{\pm1},u^{\pm1}]$.
Let $a_j$ be its projective degree over $k$.

The linear map $\iota:v\mapsto(\langle\beta_i,v\rangle)_i$ identifies
$V$ with $\R^p$ by our choice of basis.

\begin{lemma}\label{lem:interior-orders}
Every $\nu_{\mathfrak p}$ for $\mathfrak p\in\mathcal B$ is
trivial on $k^\times$. For $j\ne0$ and $0\ne\alpha\in\Z^p$,
$u^\alpha\circ G^j=\prod_i ((G^j)_i)^{\alpha_i}$ is not a monomial
in $u$ times a scalar in $k$.
\end{lemma}

\begin{proof}
A function in $k^\times$ has finite $\tau$-invariant divisor, so its
order vanishes on every infinite orbit. For $j\ne0$, all $u_i$ have
order zero at $\tau^j\mathfrak p$, whereas
$\nu_{\tau^j\mathfrak p}(\tau^j u_i)=\langle\beta_i,v_{\mathfrak p}\rangle$.
As $\mathfrak p$ varies these vectors $\iota v_{\mathfrak p}$ span
$\R^p$, proving the second assertion.
\end{proof}

\subsection{Directions detecting the degree}
Write $T=T_{F^h}$ and $U=T_G$, the latter over $k$. Since $V$
is the space of weights vanishing on $y$, it is preserved by
$T$ and $T^{-1}$. On $V$ we have $\iota T^j=U^j\iota$.
Indeed, grouping the terms of $\tau^j u_i$ by their $u$ exponents
gives nonzero coefficients in $k$, and the $y$ exponents do not
affect the weights. Lemma~\ref{lem:weights} therefore gives
\begin{equation}\label{eq:relative-upper}
 a_j\asymp\Lip(T^j|_V)\ll D_{hj}\le D_{-r}D_{hj+r}\qquad(0\le r<h).
\end{equation}
The map $U$ has infinite order. Otherwise some $G^j$ with $j>0$
has weight map $\id$ and is diagonal, contrary to
Lemma~\ref{lem:interior-orders}.

For $\mathfrak p\in\mathcal B$ and $0\ne f\in L$ write
$b_{\mathfrak p}(f)=h_f(-v_{\mathfrak p})$.
We have $-b_{\mathfrak p}(f)\le\nu_{\mathfrak p}(f)$, with
strict inequality possible because terms of least order can cancel.

\begin{lemma}\label{lem:directions}
The vectors $-v_{\mathfrak p},T(-v_{\mathfrak p})$ for
$\mathfrak p\in\mathcal B$ span $V$ by nonnegative combinations.
Moreover
\[ a_j\asymp 1+\max_{\mathfrak p\in\mathcal B}\norm{T^j(-v_{\mathfrak p})}. \]
\end{lemma}

\begin{proof}
If the first assertion fails, rational separation gives an
integral form $\alpha$ nonzero on $V$ and nonpositive on all these
vectors. The inequalities on $-v_{\mathfrak p}$ imply
$Q=\tau x^\alpha\in L$. The others give $h_Q(-v_{\mathfrak p})\le0$,
so $\tau^{-1}x^\beta\in L$ for every $\beta\in\supp Q$.
Lemma~\ref{lem:weights} gives
$h_{\tau^{-1}x^\beta}=\beta\circ T^{-1}\le h_Q\circ T^{-1}=\alpha$.
Thus $\tau^{-1}x^\beta$ is an integer multiple of $x^\alpha$ and
$Q=\pm x^\beta$ by integrality in both directions. Since
$\tau\mathfrak p$ is off the boundary, $Q$ has order zero there.
Hence $\alpha$ vanishes on each $v_{\mathfrak p}$, a contradiction.

The maximum in the assertion also bounds the norms of
$T^jT(-v_{\mathfrak p})$ up to the factor $\Lip(T)$.
Express both signs of a basis of $V$ as nonnegative combinations
of the generators. Each coordinate of $T^j$ is subadditive and
positively homogeneous, so the upper bounds extend to the unit
ball of $V$ up to a fixed factor. Applying subadditivity to
differences in both orders bounds $\Lip(T^j|_V)$. The converse
follows by evaluation and \eqref{eq:relative-upper}.
\end{proof}

\subsection{Cancellation at the boundary}
Fix $\mathfrak p\in\mathcal B$ and write $\nu=\nu_{\mathfrak p}$.
Choose monomial coordinates $(t,z_1,\ldots,z_{p-1})$ in $u$
by taking a basis for the kernel of $\nu$ on the characters
and lifting the positive generator $s$ of its image.
Thus $\nu(t)=s$ and $\nu$ vanishes on the entries of $w=(y,z)$.
In the chart $X=\tau^{-1}x$ the order $\nu$ comes from a prime of
$\Z[X^{\pm1}]$, since $\tau\mathfrak p$ is off the boundary.
It is trivial on $\Q^\times$ by Lemma~\ref{lem:interior-orders}.

\begin{lemma}
There is a prime element $H\in\Z[w^{\pm1}]$ such that
\begin{equation}\label{eq:boundary-min}
         \nu\left(\sum_i c_i(w)t^i\right)
                 =\min_{c_i\ne0}\{\ord_H c_i+si\}
\end{equation}
for all nonzero Laurent polynomials in $t$ over $\Q(w)$.
Here $\ord_H$ denotes the exponent of $H$ in a rational function.
The polynomial $H$ has positive width in some $z_i$, where
\emph{width} means the difference between largest and smallest
exponents in that variable.
\end{lemma}

\begin{proof}
Write $\mathcal O$ for the valuation ring and denote residues by
bars. Then $\mathcal O$ is the local ring at a prime divisor of the
torus over $\Q$ in the $X$ coordinates. The form
\[ \Omega=d\log t\wedge\bigwedge_{i=1}^{d-1}d\log w_i =\pm\bigwedge_{i=1}^{d}d\log X_i \]
generates the top differentials of $\mathcal O$ over $\Q$.

Each $X_i$ is Laurent in $(t,w)$ by the Laurent property in reverse time.
If the $\bar w_i$ were algebraically independent, the order of $X_i$
would be $s$ times its least $t$ exponent. Since each $X_i$ is a unit
of $\mathcal O$, all these least exponents would be zero. This would give
$T^{-1}(-v_{\mathfrak p})=0$, contrary to invertibility of $T$.
In particular $d\ge2$.

Choose a nonzero primitive polynomial $H\in\Z[w]$ of least total
degree with $H(\bar w)=0$.
It is irreducible, and some partial derivative $H_{w_j}$ is
nonzero at $\bar w$ by minimality and characteristic zero.
Write $r=\nu(H)>0$ and set $U=t^r/H^s$, a unit of $\mathcal O$.
Replacing $d\log t$ and $d\log w_j$ in $\Omega$ by $d\log U$ and
$dH$ multiplies the form by the unit $r w_j H_{w_j}$, since
$d\log U=r\,d\log t-s\,d\log H$. Thus $dH$ is nonzero modulo the
maximal ideal. This forces $r=1$, since the differential of any
element of its square vanishes modulo the ideal.

By the conormal exact sequence, $dH$ spans the kernel of restriction
to the residue field after reduction modulo $H$. The remaining
$d-1$ differentials in the new wedge stay independent. Hence the
residues of $U=t/H^s$ and of $w_i$ for $i\ne j$ are algebraically
independent. In particular the
relation ideal of $\bar w$ in $\Q[w^{\pm1}]$ is the height-one
prime $(H)$. Also $\bar w_j$ is algebraic over the other residues,
so $\overline{t/H^s}$ is transcendental over $\Q(\bar w)$.
It follows that $\nu$ restricts to $\ord_H$ on $\Q(w)$.
Let $a$ be the minimum in \eqref{eq:boundary-min}. Dividing the sum
by $H^a$ and taking residues gives
\[ \sum_{\ord_H c_i+si=a}\overline{c_i H^{-\ord_H c_i}}\,\overline{(t/H^s)}^{\,i}\ne0 . \]
This proves \eqref{eq:boundary-min}.
Since $\nu$ is trivial on $k^\times$, $H$ must have positive
width in some $z_i$. In particular $p\ge2$.
\end{proof}

If $Q\in A\setminus\{0\}$ and $b=b_{\mathfrak p}(Q)>0$, the
least exponent of $t$ in $Q$ is $-b/s$. Since $\nu(Q)\ge0$,
\eqref{eq:boundary-min} implies
\begin{equation}\label{eq:boundary-factor}
                       H^b\mid [t^{-b/s}]Q
                         \quad\text{in }\Z[w^{\pm1}].
\end{equation}

\subsection{A face of high multiplicity}
The monomial changes above preserve Haar probability measure.
In the next lemma $m$ denotes the measure in all variables and $z$
is one of the $w_i$. We estimate $m(Q)$ from the multiplicity of a
factor on one face of its Newton polytope. For related multiplicity
estimates see \cite[\S2.5]{Entropy}.

\begin{lemma}\label{lem:face-cost}
Let $Q$ be a nonzero integral Laurent polynomial in $(t,w)$, and
let $B$ be the coefficient of its lowest power of $t$. Suppose
$H\in\Z[w^{\pm1}]$ is irreducible, has positive width in $z$,
and does not divide $Q$.
If
\[ H^b\mid B,\qquad \operatorname{width}_z Q\le Cb,\qquad b\ge1, \]
then $m(Q)\gg_{C,H} b$.
\end{lemma}

\begin{proof}
Jensen's formula in $t$ gives $m(Q)\ge m(B)\ge b\,m(H)$.
This proves the assertion when $m(H)>0$. Suppose $m(H)=0$.
Shift the $z$ exponents of $H,B,Q$ separately to make their
minimum zero. Their degrees in $z$ now satisfy
\[ e=\deg_z H>0,\qquad eb\le W_0=\deg_z B \le W=\deg_z Q\le Cb . \]
These shifts preserve absolute values on the torus and divisibility
by $H^b$ in the Laurent ring.
Write $L_0$ for the leading coefficient of $H$ in $z$.
Jensen's formula applied to $H$ and its reverse in $z$, together
with nonnegativity of the measures of the two end coefficients,
gives $m(L_0)=0$. For almost every choice of the other angles
all $e$ roots $\zeta$ of $H$ lie on the unit circle.

The resultant $\operatorname{Res}_z(H,Q)$ is nonzero by
coprimality and Gauss's lemma. It is an integral Laurent polynomial
in the other variables. Let $\operatorname{Avg}$ denote integration
over those variables and averaging over the $e$ roots, counted with
multiplicity. The product formula for the resultant gives
\begin{equation}\label{eq:root-average}
 \operatorname{Avg}\log|Q(\zeta)|
   =\frac{m(\operatorname{Res}_z(H,Q))-Wm(L_0)}{e}\ge0 .
\end{equation}
Indeed the logarithms are bounded above for the fixed $Q$, and the
product formula gives integrability of their negative parts.

For $0<r<1$ let $P_{r\zeta}(z)=(1-r^2)/|z-r\zeta|^2$ be the Poisson
kernel on the circle with Haar probability measure $\mu$.
For a nonzero one-variable polynomial $R$ with roots $\alpha$ counted
with multiplicity, let $u_\alpha=\alpha/\max(1,|\alpha|)^2$. Factoring $R$
and applying the Poisson formula gives
\[ \int_{\T} P_{r\zeta}\log|R|\,d\mu =m_z(R)+\sum_\alpha\log|1-r u_\alpha\bar\zeta|, \]
where $m_z$ denotes the circle mean in $z$. For a root on the circle
the formula follows by taking the radial limit in $L^1$. Indeed,
$|1-\rho u|\ge\rho |1-u|$ for $|u|\le1$ and $0<\rho\le1$, so
dominated convergence applies as $\rho\uparrow1$.
By the same inequality, the integral for $Q$ is at least
$\log|Q(\zeta)|+W\log r$. For $B$, the root $\zeta$ has
multiplicity at least $b$, so the integral is at most
$m_z(B)+b\log(1-r)+(W_0-b)\log 2$.
Choose $r$ sufficiently close to one that $C\log r\ge-1$ and
$\log(1-r)+C\log 2\le-2$. By \eqref{eq:root-average} the averaged
integral for $Q$ is at least $-b$, whereas that for $B$ is at
most $m(B)-2b$.

Finally $H$ is independent of $t$, so we can integrate in $t$
before averaging against the Poisson kernel. Jensen's formula
gives $g=m_t(Q)-\log|B|\ge0$ almost everywhere. Since
$P_{r\zeta}\le K_r=(1+r)/(1-r)$, we obtain
\[ K_r\big(m(Q)-m(B)\big) \ge\operatorname{Avg}\int_{\T} P_{r\zeta}\,g\,d\mu \ge b-m(B). \]
Since $m(B)\ge0$ and $K_r\ge1$, we obtain $K_r m(Q)\ge b$.
\end{proof}

\begin{proposition}\label{prop:measurement}
For $0\le r<h$ and $j\in\Z$ we have $a_j\ll1+M_{hj+r}$.
\end{proposition}

\begin{proof}
Let $n=hj+r$ and $Q=\sigma^n P$. For large $a_j$ choose
$\mathfrak p$ as in Lemma~\ref{lem:directions}. Then
$v=T_{F^n}(-v_{\mathfrak p})$ has norm $\gg a_j$ since
$T_{F^{-r}}$ is Lipschitz. Also
$v_i\ge-\nu_{\sigma^{-n}\mathfrak p}(x_i)\ge -C$ by finiteness
of the divisors of the $x_i$. Choose a monomial of $P$ involving
a variable $x_i$ for which $v_i$ is largest. For large $a_j$ we get
$b=b_{\mathfrak p}(Q)=h_P(v)\ge\max_i v_i-C\deg P\gg a_j$.
The width of $Q$ in each $z_i$ is $O(a_j)$ by \eqref{eq:relative-upper},
being the sum of $h_Q=h_{\sigma^r P}\circ T^j$ at two opposite
fixed weights in $V$.

By Section~\ref{subsec:monomials} the multiplicity $c$ of $H$ in $Q$
is bounded independently of $n$.
Division by $H^c$ does not increase widths. By \eqref{eq:boundary-factor}
the lowest coefficient of $Q/H^c$ is divisible by $H^{b-c}$ with
$b-c\ge b/2$ for large $a_j$. Lemma~\ref{lem:face-cost} gives
$m_x(Q)\ge m_x(Q/H^c)\gg b$. The constants are uniform since
$\mathcal B$ is finite.
\end{proof}

\section{From relative degree to full degree}\label{sec:parameters}

Suppose $p>0$. Since $U$ has infinite order, Theorem~\ref{thm:gap}
and Lemma~\ref{lem:weights} give either $a_j\gg j^2$ for large
$|j|$ or $a_j\asymp 1+|j|$. In the former case
\eqref{eq:relative-upper} and Proposition~\ref{prop:measurement}
give the quadratic lower bounds of Theorem~\ref{thm:main}.

Suppose $a_j\asymp 1+|j|$. In general, a fixed parameter
can contribute a quadratic term to the full degree. For example, iterating
$(y,z,t)\mapsto(y,yz,zt)$ introduces the factor $y^{\binom j2}$
in the last coordinate. We exclude this possibility by specializing
$y$ over finite fields.

\subsection{Leading coefficients over the parameter field}
Replace $h$ by a multiple, using the same notation
$\tau,T,G,U,a_j$ for the resulting maps and degrees.
By Theorem~\ref{thm:gap} we can choose this multiple so that
$U$ agrees with $I+R$ near an integral $w\in\operatorname{im}R$,
where $R^2=0$ and $R\ne0$. Let $c=(c_i(y))_i$ be the
tuple of leading coefficients of $G$ at $w$. For a matrix $A_0$
with integral entries write $(c^{A_0})_i=\prod_l c_l^{(A_0)_{il}}$.

\begin{lemma}\label{lem:specialize}
The $c_i$ are signed monomials in $y$, and each entry of $c^R$
is a constant sign.
\end{lemma}

\begin{proof}
The inverse leading substitution has coefficients $c^{-I+R}$.
They belong to $\Z[y^{\pm1}]$ since $G^{-1}$ is Laurent.
Thus each entry $d_i$ of $c^R$ belongs to this ring and is
divisible by $c_i$. It suffices to show $d_i=\pm1$.

\step{Choice of specializations}
Over $k=\Q(y)$ factor the $G_i$ in $k[u^{\pm1}]$. Let
$P_1,\ldots,P_l$ be their distinct prime factors up to associates.
The vectors $(\ord_{P_j}G_i)_{i=1}^p$ span $\R^p$, since otherwise
a nonzero integral vector orthogonal to them would contradict
Lemma~\ref{lem:interior-orders}.

We can choose a nonzero $H\in\Z[y^{\pm1}]$ so that wherever
$H(y)\ne0$ the leading coefficients of $G$ and $G^{-1}$ survive,
the factorizations specialize and the $P_j$ remain pairwise coprime
nonunits. Require that all nonzero coefficients in the factorizations,
including the scalar factors, stay defined and nonzero. For each
pair and each variable in which both have positive width, shift
their least exponents in that variable to zero.
Their resultant in that variable is nonzero by Gauss's lemma.
Preserve one nonzero coefficient of each such resultant as well.
Any common nonunit factor would have positive width in some variable,
forcing the corresponding resultant to vanish.

Thus even if the $P_j$ split, no product $u^\alpha\circ G$ with
$0\ne\alpha\in\Z^p$ can specialize to a scalar times a monomial.

\step{The cover over a finite field}
Fix a specialization over a finite field $\kappa$ with $H(y)\ne0$.
Since $w$ is fixed, the leading substitution of $G^j$ is the
$j$th power of that of $G$. Its coefficients are products of integral
powers of the leading coefficients of $G$, which remain nonzero.
Thus no coordinate of any iterate vanishes identically after
specialization. Clearing monomial denominators in the composition
identities now shows that the Laurent formulas specialize correctly
for every $j\in\Z$.

In the coordinates $u=M(z,t)$ of Lemma~\ref{lem:formal}, with
$r=\operatorname{rank}R$, the leading substitution becomes
$\Lambda_0(z,t)=(\xi z,\eta t z^B)$ for constant tuples $\xi,\eta$. In particular,
$c^R=M(1,(\xi^{B_i})_i)$. For $e=2|\kappa^\times|$ we have
\[ \Lambda_0^e=\Lambda_*,\qquad \Lambda_*(z,t)=(z,t z^{eB}), \]
since $|\kappa^\times|$ divides both $e$ and $\binom e2$.

In the real weight space $\operatorname{im}(eR)=\operatorname{im}R$,
so we can use the same $M$ for every $e$. For $G^e$ and $eB$,
Lemma~\ref{lem:formal} gives $\Phi$ with leading substitution $M$
and $G^e\Phi=\Phi\Lambda_*$. In fact
\begin{equation}\label{eq:cycle-lift}
                   G\Phi=\Phi\Lambda_0 .
\end{equation}
Indeed $G\Phi\Lambda_0^{-1}$ satisfies the same equation for
$G^e$ and has the same leading substitution. Its denominators
over $\kappa(z)$ are products of monomials and powers of the
coordinates of $\Phi\Lambda_0^{-1}$. Each has a unique leading
$t$ exponent, so uniqueness in Lemma~\ref{lem:formal} applies.

The absolute exponents of $G^{en}\circ M$ are at most
$C(en+1)\le Ce(n+1)$ for $n\ge0$, with $C$ independent of
the specialization since $a_j\ll1+|j|$. Lemma~\ref{lem:formal}
applied with $eB$ gives $\norm{eB\gamma}_\infty\le Ce$ for
every $t$ exponent $\gamma$ of $\Phi$. The exponents are integers,
so in any characteristic we can divide by $e$ to get
$\norm{B\gamma}_\infty\le C$. For $\delta=[\kappa(z,t):\Phi^*\kappa(u)]$,
Lemma~\ref{lem:split} gives
\[ \delta\le \Delta=(s!)^p,\qquad s=\#\{\gamma\in\Z^r:\norm{B\gamma}_\infty\le C\}, \]
independently of $e$ and the field.

\step{Descent by the norm}
Let $N_i\in\kappa(u)$ be the norm of $z^{B_i}$, identifying
the lower field by $\Phi^*$. Lemma~\ref{lem:split} gives
integrality of $z^{\pm eB_i}$ over $\kappa[u^{\pm1}]$, hence
of $z^{\pm B_i}$. Their norms lie in $\kappa[u^{\pm1}]$ by normality,
so $N_i$ is a Laurent unit. By \eqref{eq:cycle-lift}, $\Lambda_0^*$
restricts to $G^*$ on the lower field. Taking norms in
$\Lambda_0^*z^{B_i}=\xi^{B_i}z^{B_i}$ gives $N_i\circ G=(\xi^{B_i})^\delta N_i$.
If $N_i$ were a nonconstant monomial, this identity would
contradict the choice of $H$. Thus $N_i$ is a scalar and
$(\xi^{B_i})^\delta=1$ for every $i$. Since
$c^R=M(1,(\xi^{B_i})_i)$, each $d_i$ satisfies $d_i^\delta=1$.
Thus $d_i^m=1$ for $m=\operatorname{lcm}(1,\ldots,\Delta)$.
For each sufficiently large prime $\ell$ the open set $H\ne0$
is dense over $\overline{\mathbb F}_\ell$, and every point is
defined over a finite field. Hence $d_i^m=1$ identically modulo
every such $\ell$, and therefore over $\Z$. This gives $d_i=\pm1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to treat $p>0$ with $a_j\asymp 1+|j|$.
Let $C$ have as rows the exponents of the $c_i$ in $y$.
By Lemma~\ref{lem:specialize}, $RC=0$. In the weight coordinates
of $(y,u)$ the map $T$ therefore agrees near $(0,w)$ with
\[ \mathcal L=\begin{pmatrix}I&0\\ C&I+R\end{pmatrix},\qquad (\mathcal L-I)^2=0. \]
Indeed the leading coefficients in $y$ are single monomials.
Returning to $x$ conjugates $\mathcal L$ by a unimodular matrix.
Write $L_x$ for its conjugate and $w_x=\iota^{-1}w$ for the
fixed weight. The leading coefficients in $x$ are still signs, since the
change of characters and its inverse are monomial.

To bound the full degree, fix a sign and write $W=T^{\pm1}$
and $N=L_x^{\pm1}$ with that sign. Choose $b\in V$ with
$(N-I)b=w_x$, possible since $w\in\operatorname{im}R$.
For $\nu=w_x+\epsilon b$ we have
$N^i\nu=(1+i\epsilon)w_x+\epsilon b$.
For every unit vector $v$ and $i\ge0$,
\[ \left\|\frac{N^i(v+s\nu)}{s(1+i\epsilon)}-w_x\right\| \le \epsilon\norm b+\frac{\norm{N^i}}{s(1+i\epsilon)} . \]
Since $\norm{N^i}=O(1+i)$, we can choose $\epsilon>0$ small
and then $s$ large so that every normalized vector on the left
lies in the neighborhood of $w_x$ where $W=N$. Homogeneity gives
$W^n(v+s\nu)=N^n(v+s\nu)$ for all $n\ge0$. By subadditivity,
\[ W^n v\le N^n(v+s\nu)+sW^n(-\nu) . \]
The right side is $O(1+n)$ since $\nu\in V$ and
\eqref{eq:relative-upper} applies. This upper bound on the
unit sphere gives $\Lip(W^n)\ll1+n$ by subadditivity in both
orders. Lemma~\ref{lem:weights} and composition with the finitely
many remaining powers of $F$ give $D_n\ll1+|n|$.

The leading substitution of $F^{4h}$ at $w_x$ has coefficients
one, since $\sum_{i=0}^3 L_x^i$ has even entries.
As in the proof of Theorem~\ref{thm:cover},
Lemmas~\ref{lem:formal} and~\ref{lem:split} now give recurrences
for all coordinates. Thus $M_n\ll1+|n|$ by Theorem~\ref{thm:cover}.
The matching lower bounds follow from \eqref{eq:relative-upper}
and Proposition~\ref{prop:measurement}. In the quadratic case
Theorem~\ref{thm:cover} excludes recurrences, and in the finite
order case they are immediate.
\end{proof}

\subsection{Exponential growth}

For $\varepsilon=\pm1$ the \emph{first dynamical degree}
$\lambda_1(F^\varepsilon)=\lim_{n\to\infty}D_{\varepsilon n}^{1/n}$
exists by submultiplicativity.

\begin{proposition}\label{prop:entropy}
Under the hypotheses of Theorem~\ref{thm:main}, for either sign
$\varepsilon$ we have
\[ \lim_{n\to\infty}(1+M_{\varepsilon n})^{1/n}=\lambda_1(F^\varepsilon). \]
If this value exceeds one, then $1+M_{\varepsilon n}\asymp D_{\varepsilon n}$
for all $n\ge0$.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{sec:boundary}. We may assume
$\varepsilon=1$ by inversion and $p>0$ since otherwise $F$ has
finite order. As $\tau$ fixes $y$, we have $v=Tw-w\in V$ for
$w\in\R^d$. By subadditivity
$-T^i(-v)\le T^i(w+v)-T^i w\le T^i v$.
Summing over $0\le i<j$ and using \eqref{eq:relative-upper} gives
$\norm{T^jw-w}\ll\norm w\sum_{i=0}^{j-1}a_i$. By \eqref{eq:degree-weight}
at $\one$ and $-e_k$ we obtain $a_j\ll D_{hj}\ll\sum_{i=0}^j a_i$.
Since $a_j\ge1$ is submultiplicative, $a_j^{1/j}$ converges and the
partial sums have the same exponential rate. Thus
$\lim a_j^{1/j}=\lambda_1(F)^h$.

Proposition~\ref{prop:measurement} gives $a_j\ll1+M_{hj+r}$ for
$0\le r<h$. Conversely, summing \eqref{eq:shift-mean} gives
$1+M_n\ll\sum_{i=0}^n D_i$, since $\deg(\sigma^i P)\le(\deg P)D_i$.
Taking $n$th roots on each
progression $n=hj+r$ proves the limit.
If $\lambda_1(F)>1$, the estimate of \cite[Lemma~2.2]{Entropy}
bounds each degree sum by a constant times its last term.
We apply it to $F$ and to $G$, embedding $\Q(y)$ into $\C$ for
the latter. This extension of scalars preserves degrees. Thus
$D_{hj+r}\le D_r D_{hj}\ll a_j\ll1+M_{hj+r}$, and the upper
bound for $1+M_n$ gives the reverse inequality.
\end{proof}

\subsection{Mutation loops}
We consider the Laurent phenomenon algebras of Lam and Pylyavskyy
\cite{LP} over $\Z$ with all variables mutable. A seed consists of
a cluster $x$ and irreducible exchange polynomials $E_i$ independent
of $x_i$ and divisible by no variable. Mutation replaces $x_i$
by $\widehat E_i/x_i$, where $\widehat E_i$ is $E_i$ times a
Laurent monomial in the other variables \cite[Section~2]{LP}.
A \emph{loop} is a sequence of mutations followed by a permutation
and compatible signs identifying the new seed with the initial one
and preserving the pattern in both directions.

\begin{corollary}\label{cor:LP}
Theorem~\ref{thm:main} applies to the map $F$ of any such loop in any input cluster.
\end{corollary}

\begin{proof}
Take for $A$ the \emph{upper Laurent phenomenon algebra}, the intersection
of the Laurent rings of all the clusters. The Laurent phenomenon
\cite[Theorem~5.1]{LP} gives the inclusions in \eqref{eq:ring}.
By \cite[Theorem~1.3]{Fei}, the intersection can be taken over
$x$ and its immediate neighbors. Hence $A$ is Krull, as a finite
intersection of Krull domains with the same fraction field
\cite[\S2.2 and Proposition~3.4]{PS}. The loop permutes the cluster
Laurent rings, so $\sigma A=A$.
A unit is a signed monomial in $x$. Substituting
$x_i=\widehat E_i/x_i'$ in the $i$th neighbor, we see that a
nonzero exponent of $x_i$ prevents either the monomial or its inverse
from being Laurent, since $\widehat E_i$ is a nonunit there.
Thus $A^\times=\{\pm1\}$, as in \cite[Lemma~3.4]{Daisey}.
Each mutation reverses the sign of the logarithmic volume form,
so $F$ has logarithmic Jacobian $\pm1$.
\end{proof}

\begin{example}[Sharpness of the quadratic bounds]\label{ex:sharp}
Consider the shift $F$ of the Somos-4 sequence
\[ x_{j+4}x_j=x_{j+3}x_{j+1}+x_{j+2}^2,\qquad (x_0,x_1,x_2,x_3)=(a,b,c,d). \]
For $S=a+b+c+d$ we have $D_n\asymp m_x(\sigma^n S)\asymp n^2$
as $|n|\to\infty$.

The logarithmic Jacobian is one, and reversal conjugates $F$ to
$F^{-1}$. Mutation at the first vertex followed by a cyclic shift
gives $F$ and restores the skew-symmetric exchange matrix with
$(b_{12},b_{13},b_{14},b_{23},b_{24},b_{34})=(-1,2,-1,-3,2,-1)$.
The exchange binomials $bd+c^2$, $c^3+ad^2$, $a^2d+b^3$, $ac+b^2$
are pairwise coprime since their exponent differences are primitive
and pairwise nonproportional. Hence both seeds are coprime.
By \cite[Theorem~1.5]{BFZ}, $F$ preserves the \emph{upper bound},
the intersection of the Laurent rings of the initial cluster and
its four neighbors. As in Corollary~\ref{cor:LP} this gives \eqref{eq:ring}.

Reversal gives $D_{-n}=D_n$, and homogeneity gives $h_{x_j}(\one)=1$.
Write $d_j=h_{x_j}(-e_1)$. We recall the
calculation in \cite[Example~3.6]{FH}. By Lemma~\ref{lem:weights},
\[ d_{j+4}+d_j=\max(d_{j+3}+d_{j+1},2d_{j+2}),\qquad (d_0,d_1,d_2,d_3)=(-1,0,0,0). \]
The second differences $s_j=d_{j+2}-2d_{j+1}+d_j$ satisfy
$s_{j+2}+2s_{j+1}+s_j=\max(0,s_{j+1})$. Starting at $(-1,0)$
we obtain the repeating sequence $(-1,0,1,-1,1,0,-1,2)$, so
$d_{j+8}=d_j+j+4$.
In particular $d_j$ is nondecreasing for $j\ge0$. Since
$d_{-3}=d_{-2}=d_{-1}=0$, the weight at $-e_i$ is $d_{j+1-i}$.
Thus \eqref{eq:degree-weight} gives $D_n=1+\sum_{j=n}^{n+3}d_j
\asymp n^2$ for $n\ge1$.

Theorem~\ref{thm:main} now gives $m_x(\sigma^n S)\gg n^2$.
For the upper bound let $u_j=x_j(\one)$. By cluster positivity
\cite[Theorem~4.10]{GHKK}, $|x_j|\le u_j$ on $\T^4$.
The ratios $r_j=u_j u_{j+2}/u_{j+1}^2$ satisfy
$r_{j+2}r_j=(1+r_{j+1})/r_{j+1}^2$ \cite[(4.3)]{Hone}.
For consecutive ratios $r,s$, substitution shows that
$rs+1/r+1/s+1/(rs)$ is invariant and hence equal to $4$.
Thus $1/4\le r_j\le16$. Since $\log r_j$ is the second difference
of $\log u_j$, summing twice gives $\log u_j=O(1+j^2)$.
The bound $|\sigma^n S|\le\sum_{j=n}^{n+3}u_j$ proves the claim.
\end{example}

\Needspace{7\baselineskip}
\section{The slope of Mahler measure}\label{sec:slope}

For Laurent polynomials with the same Newton polytope,
Lemma~\ref{lem:log-weight} bounds the difference of their Mahler
measures after composition with $F^n$ by $O(\log(2+D_n))$.
Throughout this section assume the coordinates satisfy linear
recurrences. We improve this bound to $O(1)$ by computing the
slope on each progression. We use Theorem~\ref{thm:cover} without
assuming \eqref{eq:ring}.

Over a nonempty Zariski open set $\Phi$ is finite \'etale. The omitted
set meets $\T^d$ in a null set. We number the sheets measurably using
the first chart containing each point in a countable trivializing cover.
On any sheet $(z,t)$ over $x\in\T^d$, for $\varepsilon=\pm1$ and $0\le a<q$ define
\[ v(x)=\varepsilon\big(\log|z^{B_1}|,\ldots,\log|z^{B_r}|\big),\qquad w_{\varepsilon,a}(x)=T_{F^a}\big(T_\Phi(0,v(x))\big). \]

\begin{theorem}\label{thm:slope}
The vector $w_{\varepsilon,a}$ is independent of the branch almost
everywhere. For every $f\in K^\times$ there is an $\eta>0$ such that
\[ \int_{\T^d}\exp\!\left(\eta\left|\log|\sigma^{\varepsilon qn+a} f(x)|-n h_f(w_{\varepsilon,a}(x))\right|\right)d\mu(x)=O_f(1). \]
The error inside the absolute value is $O_{x,f}(\log(2+n))$ almost
everywhere, and
\[ m_x(\sigma^{\varepsilon qn+a} f)=n\int_{\T^d} h_f(w_{\varepsilon,a}(x))\,d\mu(x)+O_f(1). \]
For two nonzero Laurent polynomials over $\Q$ with the same Newton
polytope, the measures of their iterates differ by a bounded amount
for all integer times.
\end{theorem}

For a function satisfying a recurrence, \eqref{eq:rat-expansion}
writes its iterates at step $q$ as a sum of geometric progressions
on the cover. We recover the summands by differentiation to control cancellation.

\begin{lemma}\label{lem:exp-sum}
Identify $K$ with $\Phi^*K$ and write $E=\Q(z,t)$. Suppose
$Z_n=\sum_{i=1}^s c_i\lambda_i^n\in K^\times$ for $n\ge1$,
where $c_i,\lambda_i\in E^\times$ and $\lambda_i/\lambda_j$
is nonconstant for $i\ne j$. If $\deg Z_n=O(n)$, then for some $\eta>0$
\[ \int_{\T^d}\exp\!\left(\eta\left|\log|Z_n|-n\max_i\log|\lambda_i|\right|\right)d\mu=O(1). \]
\end{lemma}

\begin{proof}
We work with sufficiently large $n$. Say that $b_n$ has a
\emph{bounded positive moment} if $\int|b_n|^\eta\,d\mu=O(1)$
for some $\eta>0$. This property passes to finite sums and
products by H\"older's inequality.

For a polynomial $P$ of degree at most $m\ge1$ in each variable
and any nonzero coefficient $c$ we have
\[ \int_{\T^d}|P|^{-\eta}\,d\mu\ll_{d,m,\eta}|c|^{-\eta}\qquad(0<\eta<1/m). \]
In one variable write $P=a\prod(v-\alpha)$. Then
$|c|\le2^m|a|\prod\max(1,|\alpha|)$. For $|v|=1$ and
$\alpha\ne0$, write $\omega=\alpha/|\alpha|$. Then
$|v-\alpha|/\max(1,|\alpha|)\ge |v-\omega|/2$ by the triangle inequality.
Apply H\"older's inequality using $m\eta<1$, then integrate
one variable at a time following the exponents of $c$.

If $g\in E(u)$ is regular at zero, $g(1/n)$ has a bounded positive
moment on every branch. In a $K$-basis of $E$, multiplication by
$g$ has entries in $K(u)$ regular at zero, since multiplication by
its denominator at zero is invertible. Write the entries as quotients
of polynomials in $(x,u)$ with denominators nonzero at $u=0$.
At $u=1/n$ the numerators are bounded and one coefficient of each
denominator stays bounded away from zero. Thus the matrix norm
has a bounded positive moment, as does each eigenvalue $g(1/n)$.

Choose a rational linear combination $D$ of the Euler derivations
in $x$ such that $\ell_i=D\lambda_i/\lambda_i$ are distinct.
Indeed the derivations extend uniquely to $E$ and span the
$E$-space of $\Q$-derivations by separability. Each nonconstant
ratio excludes only a proper linear subspace of choices.
With $Du=0$ define the $s\times s$ matrix $V(u)$ recursively by
\[ V_{0i}=c_i,\qquad V_{k+1,i}=\ell_i V_{ki}+u D V_{ki}\quad(0\le k<s-1). \]
The determinant at zero is a nonzero Vandermonde determinant times
$\prod_i c_i$. Thus the entries of $V(u)^{-1}$ are regular at zero,
so $\norm{V(1/n)^{-1}}$ has a bounded positive moment.

The product rule gives the identity of column vectors
\[ \left(\frac{D^k Z_n}{n^k Z_n}\right)_{0\le k<s}=V(1/n)\left(\frac{\lambda_i^n}{Z_n}\right)_{1\le i\le s}. \]
Each nonzero entry on the left is a product of at most $s-1$
terms $DH/(nH)$ with $H$ a successive derivative of $Z_n$.
By the quotient rule $\deg H=O(n)$, so \eqref{eq:euler} bounds
the moment of order $1/2$ of each factor. Multiplication by
$V(1/n)^{-1}$ shows that $b_n=\max_i|\lambda_i|^n/|Z_n|$ has a
bounded positive moment. So does $b_n^{-1}\le\sum_i |c_i|$.
The integrand in the lemma is $\max(b_n,b_n^{-1})^\eta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slope}]
First let $f$ be a nonzero polynomial. By the finite span criterion,
the functions satisfying recurrences form a $\sigma$-stable algebra.
Thus $\sigma^a f$ satisfies a recurrence. By Corollary~\ref{cor:rational}
write $(\sigma^a f)\circ\Phi=\sum_\gamma b_\gamma(z)t^\gamma$.
For $Z_n=\sigma^{\varepsilon qn+a}f$, \eqref{eq:rat-expansion}
then gives a sum with coefficients $b_\gamma(z)t^\gamma$ and
ratios $z^{\varepsilon B\gamma}$. Quotients of distinct
ratios are nonconstant by injectivity of $B$, and $\deg Z_n=O_f(n)$
by Theorem~\ref{thm:cover}. By Lemma~\ref{lem:weights},
\[ \max_{\gamma:\,b_\gamma\ne0}\langle\gamma,v(x)\rangle=h_{(\sigma^a f)\circ\Phi}(0,v(x))=h_f(w_{\varepsilon,a}(x)). \]
Lemma~\ref{lem:exp-sum} proves the exponential bound for polynomials.
For $f=x_i$ this identifies the $i$th entry of $w_{\varepsilon,a}$
on every sheet with the same $L^1$ limit of
$n^{-1}\log|\sigma^{\varepsilon qn+a}x_i|$, proving independence.

For a quotient both the logarithms and the weights subtract, so
H\"older's inequality gives the bound with a possibly smaller $\eta$.
The probability that the absolute error exceeds $2\log n/\eta$
is $O_f(n^{-2})$. Borel--Cantelli gives the almost everywhere
estimate, and integration gives the slope formula. Equal Newton
polytopes give equal slopes on each of the finitely many progressions
in both directions.
\end{proof}

In Example~\ref{ex:first} we have $q=1$ and $T_\Phi(0,v)=|v|(1,1)$.
Hence for both time directions
\[ m_x(\sigma^{\pm n}f)=n\,h_f(1,1)\int_{\T^2}\big|\log|z|\big|\,d\mu+O_f(1). \]
For $f=x_0$ this recovers Hone's slope \cite[Theorem~2.2]{Hone}.
For $f=x_0/x_1$ the measure remains bounded.

\section{Fixed directions and supporting shears}\label{sec:gap}

In Sections~\ref{sec:gap}--\ref{sec:open} let $T$ be as in
Theorem~\ref{thm:gap} on $V=\R^p$ with the coordinate order and
sup norm. We write $\Int,\ri,\cl$ for interior, relative interior
and closure, with subscripts indicating the ambient space.
A \emph{rational polyhedral cone} has finitely many rational generators.

We seek a two-sided linear bound for $\mathcal L_j=\Lip(T^j)$ under the assumption
\begin{equation}\label{eq:small}
       \mathcal L_N=o(N^2)
       \quad\text{along an unbounded sequence of positive integers }N.
\end{equation}

At the same time we show that, after passage to a power, the iterates
$T^j$ dominate the corresponding powers of a \emph{shear} $L=\id+R$
with $R$ integral and $R^2=0$. We induct on the codimension of the
common space of linearity defined below. A nonzero fixed point on
the quotient gives a tangent with smaller codimension. A supporting
shear for the tangent then works for $T$ as well.

Call a step \emph{free} if $Tx=Lx$. Once we have this shear, every
integral orbit has long intervals of free steps. The difficulty is to control the changes in
$Rx$ between these intervals. In Section~\ref{sec:linear} the linear
bounds for tangents yield a point of $RV$ in the interior of the
free cone $\{x:Tx=Lx\}$. This lets us prescribe $Rx$ at an interior
point. In Section~\ref{sec:open} we use reflections on $RV$ to bound
growth in reverse time and complete the induction.

\subsection{Elementary reductions}

Each coordinate of each iterate is \emph{sublinear}, that is,
subadditive and positively homogeneous. Let
$b_j=\max_{i,\pm}\norm{T^j(\pm e_i)}$ for the standard vectors $e_i$.
By subadditivity in both orders, $b_j\le\mathcal L_j\le p b_j$.
On each full-dimensional piece the matrix is unimodular, since the
inverse is also piecewise integral linear. Cofactors and subdivision
of segments give $\mathcal L_{-N}\ll_p(1+\mathcal L_N)^{p-1}$,
so both signs have polynomial bounds along \eqref{eq:small}.
Every power $T^h$, $h>0$, still satisfies \eqref{eq:small}, since
$\mathcal L_{h\lfloor N/h\rfloor}\le\mathcal L_N\max_{0\le i<h}\mathcal L_{-i}$.
A two-sided linear bound passes back to $T$ by considering residues.

Define the \emph{common space of linearity} by
\[ A=A(T)=\{a:T^j a+T^j(-a)=0\text{ for all }j\in\Z\}. \]
Equality means that for each coordinate of each power all defining
forms agree at $a$. Finitely many equations suffice, so $A$ is
rational. Subadditivity at $a$ and $-a$ gives
$T^j(x+a)=T^j x+T^j a$ for $a\in A$.
Applying the definition to $Ta$ and $T^{-1}a$ gives $T(A)=A$.
The restriction is a lattice automorphism. The map $\bar T$ induced on
$V/A$ is a homeomorphism, bijective on the projected lattice, and
$\Lip(\bar T^j)\le \mathcal L_j$ in the quotient norm. Write $\pi x=\bar x$
for projection.

Suppose $Tu-u\in A$. The \emph{tangent map}
$U=D_uT$ is given by $Uz=\lim_{\epsilon\downarrow0}(T(u+\epsilon z)-Tu)/\epsilon$.
In each coordinate we take the maximum of the \emph{active forms},
those attaining equality at $u$. Thus $T(u+z)=Tu+Uz$ for all small
$z$. The tangent is constant on $u+A$, which contains the orbit of $u$.
Differentiating the inverse identities gives $U^{-1}=D_{Tu}(T^{-1})=D_u(T^{-1})$.
For every fixed $j\in\Z$ we therefore have
\[ U^j=D_u(T^j),\qquad U^j\le T^j,\qquad \Lip(U^j)\le\mathcal L_j,\qquad A(U)\supseteq A+\R u . \]
Indeed, the active forms are a subset of the defining forms and
agree on $A+\R u$. The Lipschitz bound follows by rescaling.

\subsection{A fixed point on the quotient}

\begin{proposition}\label{prop:ray}
Under \eqref{eq:small}, after replacing $T$ by a positive power,
either $T$ is a shear or $\bar T$ has a nonzero fixed point in $V/A(T)$.
\end{proposition}

\begin{proof}
Pass to a power maximizing $\dim A$ among all positive powers and
call it $T$. Since $A(T^h)\supseteq A(T)$ for $h>0$, all further
powers have the same space $A$.
By \eqref{eq:small} all eigenvalues on $A$ have modulus at most one, hence
exactly one by unimodularity. The characteristic polynomials of the powers
have bounded integral coefficients, so each eigenvalue is a root of unity.
A Jordan block of size at least three forces quadratic or faster growth at
every large time. Pass to a power so $T|_A=\id+J$ with $J^2=0$.
If $A=V$ this proves the claim.

It remains to find an invariant positive ray of $\bar T$.
Its dilation must be one by the polynomial bounds for both
signs along \eqref{eq:small}.

\step{Producing a nonzero direction}
Let $C_0$ consist of the $x$ for which some $c\in A$ makes
$T^m x-mc$ bounded above coordinatewise for $m\in\Z$. This is a convex cone.
It contains $A$ and is invariant under $T^{\pm1}$ by reindexing. Choose
an integral $x\notin A$ and write $x_j=T^j x$. We use a weighted
average so that shifting the orbit gives a small error at the last
term even when $\mathcal L_N$ is much larger than $N$. With
$0\le j<N$ in each sum, let
\[ s_N=\sum_{j<N}(N-j)\norm{\pi x_j},\qquad u_N=\frac1{s_N}\sum_{j<N}(N-j)x_j,\qquad \beta_N=\frac1{s_N}\sum_{j<N}x_j. \]
The projected lattice is discrete and all $\pi x_j$ are nonzero, so
$s_N\gg N^2$ and $\norm{\pi u_N}\le1$. For each fixed $h>0$, the terms
with $j<N-h$ contribute at most $1/h$ to $\norm{\pi \beta_N}$, and the last
$h$ contribute $O_{h,x}(\mathcal L_N/s_N)$. Hence $\pi \beta_N\to0$.

For each fixed $m\in\Z$, shifting the weights gives
\[ \sum_{j<N}(N-j)(x_{j+m}-x_j) =m\sum_{j<N}x_j+O_{m,x}(N+\mathcal L_N). \]
Indeed for $w_i=(N-i)\mathbf 1_{0\le i<N}$ the coefficient
$w_{i-m}-w_i-m\mathbf 1_{0\le i<N}$ vanishes off the two end regions of
width $|m|$. At the start it is $O_m(N)$ on fixed orbit points. At the
end it is $O_m(1)$ and $x_{N+i}=T^i(T^N x)$ for $i$ in a fixed finite set.
Choose $a_N\in A$ so $v_N=u_N-a_N$ lies in a fixed complement, hence is bounded.
Subadditivity, translation along $A$ and the shift give
\[ T^m v_N-v_N\le m c_N+o(1),\qquad c_N=\beta_N-Ja_N . \]
Taking $m=\pm1$ bounds $c_N$ on both sides. Pass to a common subsequence
with $v_N\to v$ and $c_N\to c\in A$. For every fixed $m$ we obtain
$T^m v\le v+mc$, so $v\in C_0$.

We need to exclude cancellation in the average, which could give
$\pi v=0$. Since $T^m|_A=\id+mJ$, the coordinates of
$T^m+T^{-m}-2\id$ descend to $V/A$.
For a sublinear function $h$ the \emph{width} in direction $a$
is $h(a)+h(-a)\ge0$. Widths add under addition of functions.
Hence the only direction in the quotient where all these widths vanish
is zero, by the definition of $A$. Select a finite subcollection with that
property and let $f$ be its sum. Averaging the defining forms of the
maximum $f$ yields a linear $\ell$ with $f>\ell$ away from zero.
By compactness $f(w)\ge\ell(w)+\eta\norm{w}$ for some $\eta>0$.
Applying the shift identity for $m$ and $-m$ cancels the drifts and gives
\[ \ell(\pi u_N)+\eta \le s_N^{-1}\sum_{j<N}(N-j)f(\pi x_j)=o(1). \]
It follows that $\pi v\ne0$.

\step{Ray or larger subspace}
Write $S=\cl(\pi C_0)$. If $S$ is not a subspace, choose a unit $w_0\in S$
with $-w_0\notin S$. For $w\in S$ in the closed unit ball, take the unit vector in the
direction of the following expression, with value $w_0$ at zero.
\[ \norm{w}\frac{\bar T w}{\norm{\bar T w}}+(1-\norm{w})w_0. \]
It never vanishes by invariance of $S$ and the choice of $w_0$.
This continuous self-map of a compact convex set has a Brouwer fixed
point on the sphere, giving the required ray.

Otherwise $\pi C_0=S$ by convexity and density, as seen by approximating
vertices of a small surrounding simplex at any point of $S$. Since
$A\subset C_0$, the cone $C_0$ is a subspace. For admissible drifts $a,b$
of $x,-x\in C_0$,
\[ 0\le T^m x+T^m(-x)\le m(a+b)+O_x(1)\qquad(m\in\Z). \]
The two signs force $a=-b$. Thus the drift $c(x)$ is unique and
$T^m x=m c(x)+O_x(1)$. Subadditivity in the two signs gives additivity
of $c$, and homogeneity makes it linear. Reindexing gives $cT=c$.
Applying $c$ to the asymptotic yields $c^2=0$. Since $c|_A=J$, every
$c(x)$ is fixed by $T$.

On $C_0$ define $U=T-c$. Translation along $A$ gives $U^m=T^m-mc$ for
every $m\in\Z$. These maps are coordinatewise subadditive and uniformly
bounded on both signs of a basis of $C_0$. Subadditivity on this subspace gives a common Lipschitz bound $M$ in the ambient sup norm.
On the compact unit sphere of $C_0$, the Arzel\`a--Ascoli theorem gives
two powers $U^i,U^j$, $0<i<j$, uniformly within $1/(2M)$.
Composing on the left with $U^{-j}$ shows that $F=U^{j-i}$ satisfies
$\norm{F^{-1}z-z}\le\norm{z}/2$. By subadditivity of its coordinates
$F^{-1}-\id$ is therefore $1/2$-Lipschitz.

For $z=F(x)+F(y)-F(x+y)\ge0$, subadditivity of $F^{-1}$ gives
\[ F^{-1}(F(x+y)+z)-F^{-1}(F(x+y))\le0 . \]
At a coordinate attaining $\norm{z}$ the left side is at least
$\norm{z}/2$. Thus $z=0$ and $F$ is linear. The automorphism
$T^{j-i}=F+(j-i)c$ on $C_0$ is linear, so the common space of
linearity of this power contains $C_0\supsetneq A$, contrary to our choice.
\end{proof}

\subsection{Long intervals of free motion}

Suppose $T$ satisfies \eqref{eq:small} and admits a
\emph{supporting shear} $L=\id+R$, meaning that
\begin{equation}\label{eq:support}
 R\in\operatorname{Mat}_p(\Z),\qquad R^2=0,\qquad T^j\ge L^j=\id+jR\quad(j\in\Z).
\end{equation}
Write $e(x)=Tx-Lx$ for the \emph{defect} at $x$ and
$D=\{e=0\}$ for the \emph{free cone}.

Which orbits are free for all time? The possible velocities lie in
$Y=RV$. Write $K=D\cap Y$ and let $W=K\cap(-K)$ be its
\emph{lineality space}, the largest linear subspace contained in $K$. Then
\[ C:=D\cap R^{-1}W=\{x:T^j x=x+jRx\text{ for every }j\in\Z\}. \]
Indeed, for $x\in D\cap R^{-1}W$ the whole line $x+\R Rx$ lies in $D$,
and $R$ is constant along the line. Conversely if the formula holds,
then $x+jRx\in D$ for every integer $j$. Divide by $|j|$ and pass
to the limit in both directions to get $\pm Rx\in K$.

These cones and subspaces are rational polyhedral. For $a\in A$
apply \eqref{eq:support} at $a$ and $-a$ to obtain $T^j a=L^j a$.
Conversely $x,-x\in C$ gives $T^j x+T^j(-x)=0$ for all $j$.
Thus $A=C\cap(-C)$. Also $RA\subset A\cap Y=W$, since
$T(A)=A$ and opposite points of $K$ are fixed. Both $D$ and $C$
are invariant under translation by $A$.

Write $x_j=T^j x$ and $r_j=Rx_j$. The forward support at
$x_j$ and the backward support at $x_{j+1}$ give
\begin{equation}\label{eq:mono}
        r_j\le x_{j+1}-x_j\le r_{j+1}\qquad(j\in\Z).
\end{equation}
Thus each coordinate has nondecreasing first differences and
$0\le e(x_j)\le r_{j+1}-r_j=Re(x_j)$. For $m=\lfloor N/2\rfloor$,
summing before and after $m$ gives $x_N\ge x+mr_0+(N-m)r_m$.
Along \eqref{eq:small} we obtain for fixed $x$
\begin{equation}\label{eq:window}
 \sum_{j=0}^{m-1}\norm{e(T^j x)}_1
 \le\norm{r_m-r_0}_1
 \le\frac{\norm{T^N x-x-NRx}_1}{N-m}=o(N).
\end{equation}
Here $\norm{\cdot}_1$ denotes the sum of absolute values of the
coordinates. For integral $x$, every nonzero defect contributes at
least one. Thus only $o(N)$ of the first $m$ steps fail to be free.

If $Y=W$, then $C=D$. Every integral orbit meets $D$ and is
therefore free for all time. Thus $T=L$ on the lattice and hence
everywhere by homogeneity and continuity. This includes $R=0$.

\subsection{Reduction to tangents}

\begin{lemma}\label{lem:visit}
The invariant positive rays of $\bar T$ are precisely the rays in
$\bar C=\pi C$, and $\bar T$ fixes each of them pointwise.
If $A\ne V$, at least one such ray exists.
\end{lemma}

\begin{proof}
If $x\in C$, then $Tx-x=Rx\in W\subset A$. Conversely an invariant
ray has dilation one by the polynomial bounds in both time directions
along \eqref{eq:small}. Hence the orbit of a lift stays in one coset
of $A$. Its defect is constant, since $e$ is unchanged by translations
along $A$. By \eqref{eq:window} this constant vanishes, so the orbit
is free for all time.

If $A\ne V$, choose integral $x\notin A$. Its free intervals have unbounded lengths
by \eqref{eq:window}. Take their middle points, project to $V/A$
and normalize. The projections are nonzero by invertibility.
Pass to a convergent subsequence. For each fixed $i\in\Z$ the
function $e\circ T^i$ descends to the quotient and vanishes at all
sufficiently late terms of the subsequence. By continuity every
lift of the limit is free at every step, as required.
\end{proof}

For $u\in C\setminus A$ we have $Tu-u\in A$. The tangent $U=D_uT$
satisfies \eqref{eq:small} and inherits \eqref{eq:support} since
$T^ju=L^ju$ for all $j$. As $A(U)\supsetneq A$, induction will give
a linear bound for each such tangent. No uniformity in $u$ is needed.

\section{Limiting velocities and affine tails}\label{sec:linear}

Let $U$ satisfy the hypotheses of Theorem~\ref{thm:gap} with the
support \eqref{eq:support} and $\Lip(U^n)=O(1+n)$ for $n\ge0$.
Write $e_U=U-L$, $D_U=\{e_U=0\}$ and $K_U=Y\cap D_U$.

\subsection{The limiting velocity}

For fixed $x$, the velocities $r_j=RU^j x$ increase coordinatewise by
\eqref{eq:mono}. They are bounded above since $U^n x\ge U^j x+(n-j)r_j$
for $n\ge j$ and the bound on $U^n x/n$ is independent of $j$.
Thus the steps $U^{j+1}x-U^j x$ have the same limit as $r_j$
by \eqref{eq:mono}. Taking their averages and summing the
bounds on the defects gives
\begin{equation}\label{eq:velocity}
 H(x)=\lim_n RU^n x=\lim_n U^n x/n,\qquad
 \sum_{j\ge n}\norm{e_U(U^j x)}_1\le\norm{H(x)-RU^n x}_1 .
\end{equation}
We call $H(x)$ the \emph{velocity} of $x$. The same argument gives these limits for any single orbit of at most
linear growth. Here $H$ is Lipschitz, sublinear coordinatewise, invariant
under $U$ and at least $R$. Homogeneity and continuity give $UH(x)=H(x)$,
so $H(x)\in K_U$. Integral inputs have increasing bounded integral
velocities and hence eventually free motion. In particular $H$ is integral
on the lattice.

Each coordinate $h$ of $H$ is a finite maximum of integral linear
forms. By separation, $h$ is the support function of the compact
convex set of linear forms dominated by $h$. Since $h(\Z^p)\subseteq\Z$,
this set is the convex hull of its finitely many lattice points
\cite[Corollary~10 in the arXiv version]{DST}. For the symmetric
case see Thurston's theorem on seminorms \cite[Theorem~1]{Salle}.

\subsection{Stabilization on every face}

\begin{lemma}\label{lem:tails}
For every real $x$ there is an \emph{intercept} $B(x)$ with
$U^n x=B(x)+nH(x)$ for all sufficiently large $n$. Moreover
\begin{equation}\label{eq:intercept}
       B(U^k x)=B(x)+kH(x)\quad(k\in\Z),\qquad RB(x)=H(x).
\end{equation}
Stabilization is locally uniform on the relative interior of each cone
of a finite rational fan for $H$. On each such relative interior,
every coordinate of $B$ is a finite maximum of integral linear forms.
For integral $x$ the least $n\ge0$ such that all steps from
time $n$ onward are free is $O(\norm{x})$.
\end{lemma}

\begin{proof}
Set $B_n=U^n-nH$. By \eqref{eq:mono}, the sequence decreases in every coordinate,
with
\[ B_j(x)-B_{j+1}(x)=H(x)-r_j-e_U(U^j x)\ge H(x)-r_{j+1}\ge0 . \]
Choose a finite rational simplicial fan for $H$ covering $V$.
Fix a nonzero cone $Z$ with linearly independent integral generators
$v_1,\ldots,v_l$. On $Z$ each coordinate $b_n$ of $\id-B_n$ is
a nonnegative minimum of integral linear forms. Each of these forms
$\lambda$ therefore gives a tuple $(\lambda(v_i))_i\in\Z_{\ge0}^l$.
For $x=\sum_i t_i v_i\in Z$ and $z=\sum_i v_i$ we have
\[ 0\le b_n(x)\le(\max_i t_i)b_n(z)\ll_Z\norm{x}, \]
by using a minimizing form at $z$ and stabilization at this integral
point. Thus $B=\lim_n B_n$ exists with $\norm{B(x)}\ll\norm{x}$.

On a compact subset of $\ri Z$ all $t_i$ are bounded below by a
positive constant. The estimate bounds every entry of every tuple
attaining the minimum there. Only finitely many restrictions of minimizing
forms to $Z$ can occur. Thus on this compact set $b_n$ is
the minimum over a subset of a fixed finite list. There are
only finitely many such functions, so monotonicity gives stabilization.
At the origin stabilization is automatic.

On $\ri Z$ the limit of $b_n$ is the minimum over the tuples
occurring for arbitrarily large $n$. Each gives an upper bound by
passage to the limit, and at every point some such tuple attains it
by the preceding finiteness. It suffices to take the minimal tuples
in the coordinate order. Their number is finite by Dickson's lemma.
Indeed any infinite sequence in $\Z_{\ge0}^l$ has a coordinatewise
nondecreasing subsequence by successive extraction, and every tuple
dominates a minimal one by descent. This proves the assertion on $B$.

Applying $R$ and using $RH=0$ gives $RB=H$ by \eqref{eq:velocity}. Reindexing
the formula gives the other identity in \eqref{eq:intercept}. Once $r_n=H(x)$
all later defects vanish. Quantitatively,
\[ n\norm{H(x)-RU^n x}_1\le\norm{x-B(x)}_1\ll\norm{x} \]
by summing the differences $B_j-B_{j+1}$. For integral $x$ the norm on the left
after division by $n$ is either zero or at least one.
\end{proof}

\begin{lemma}\label{lem:reverse}
The intercept map $B$ is injective and $B(U^k x)=(\id+kR)B(x)$
for $k\in\Z$. On a dense open union of finitely many open polyhedral
cones $C_i$ it is given by integral unimodular matrices $M_i$. Thus
\[ U^k x=M_j^{-1}(\id+kR)M_i x \qquad(x\in C_i,\ U^k x\in C_j). \]
In particular $\Lip(U^k)=O(1+|k|)$ in both directions.
\end{lemma}

\begin{proof}
We need no continuity of $B$ across the faces. Equal intercepts
give equal velocities by \eqref{eq:intercept} and hence identical
sufficiently late iterates. Invertibility gives injectivity.
The intertwining identity also follows from \eqref{eq:intercept}.

Subdivide the full-dimensional cones of Lemma~\ref{lem:tails} by
the forms giving $B$, and take their interiors $C_i$. On a small open
ball in each cone, $B=(\id-mR)U^m$ for a fixed sufficiently large $m$
by local stabilization and $RB=H$. Both factors are unimodular on
each full-dimensional piece, proving the claim about $M_i$.
The formula for $U^k$ follows. For each $k$ it holds on a dense
open set since $U^k$ is a homeomorphism. The finitely many candidate
matrices have norms $O(1+|k|)$, so the same bound holds for
$\norm{U^k x}$ on the unit ball by continuity. Testing at $\pm e_i$
proves the Lipschitz bound.
\end{proof}

\begin{example}\label{ex:intercept}
Hone's map in Example~\ref{ex:first} already has a discontinuous
intercept. Its weight map and a supporting shear are given by
\[ U(u,v)=(v,2v_+-u),\qquad R(u,v)=(v-u)(1,1),\qquad v_+=\max(v,0) . \]
Writing $U^n=(X_n,X_{n+1})$ gives, for $n\ge2$,
\[ X_n=\max\{u+n(v-u),\ -3u+2v+n(u-v),\ u+2v-n(u+v)\}. \]
For $n=2$ the maximum is $2v_+-u$. Substituting $U$ gives $X_{n+1}$
by considering the two signs of $v$. Swapping coordinates conjugates
$U$ to its inverse and $R$ to $-R$, giving the support in both
directions. The velocity is $H(u,v)=\max\{|u-v|,-u-v\}(1,1)$.
For $u>v>0$ the intercept $B(u,v)=(-3u+2v,-2u+v)$ tends to
$(-1,-1)$ as $(u,v)\to(1,1)$, yet $B(1,1)=(1,1)$.
\end{example}

\subsection{Interior velocities}

\begin{lemma}\label{lem:openvelocity}
For $x$ in a dense open set we have $H(x)\in\Int_Y K_U$, and
\begin{equation}\label{eq:interior}
                 \Int_Y K_U=Y\cap\Int_V D_U .
\end{equation}
\end{lemma}

\begin{proof}
Take an open ball whose closure lies in the interior of one
full-dimensional cone of the fan in Lemma~\ref{lem:tails}.
On this ball $H=RU^n$ for a single $n$. Its image is open
in $Y$ since $U^n$ is a homeomorphism and $R$ is onto $Y$.
As $H$ takes values in $K_U$ and the union of these balls
is dense and open, this proves the first assertion.

For $y\in\Int_Y K_U$ the map $J=D_yU$ fixes $Y$ pointwise, since
$U$ fixes a relative neighborhood of $y$ in $Y$. It inherits
\eqref{eq:support} since $U^j y=y=L^j y$ and has a forward linear
bound. Thus the case $Y=W$ following \eqref{eq:window} applies
to $J$, giving $J=L$. The exact local formula proves that
$y\in\Int_V D_U$. The reverse inclusion follows by restriction to $Y$.
\end{proof}

For $r\in Y$ we can now minimize the velocity over all lifts of $r$.
Choose $w\in\Int_Y K_U$ and $x$ with $Rx=r$. Then
\begin{equation}\label{eq:minimum}
 P_U(r):=\min_{Rx'=r}H(x')=\lim_{b\to\infty}H(x+bw),
\end{equation}
where the minimum is simultaneous in every coordinate. Indeed, the
limit is eventually attained since $H$ is a finite maximum of linear
forms in each coordinate and $H(w)=0$. For any other lift $x'$,
the difference $x+bw-x'$ lies in $D_U\cap\ker R$ for $b$ large
by \eqref{eq:interior}. It is fixed, so subadditivity gives
$H(x+bw)\le H(x')$. Choosing $x$ linearly in $r$ shows that each
coordinate of $P_U$ is a finite maximum of linear forms, those
surviving in the limit. We have $P_U(r)\in K_U$ and $P_U(r)\ge r$.
Equality holds on $K_U$, since $x+bw$ then has a free future for
$b$ large. For instance, in Example~\ref{ex:intercept} we have
$P_U(a,a)=|a|(1,1)$. Indeed adding $b(1,1)$ to $(u,v)$ preserves
$a=v-u$ and makes the third slope $-u-v-2b$ negative.

\subsection{A perturbation on the quotient}

\begin{proposition}\label{prop:interior}
Suppose $T$ satisfies \eqref{eq:small} and \eqref{eq:support}.
If every tangent $U=D_uT$ at $u\in C\setminus A$ satisfies
$\Lip(U^n)=O_u(1+n)$ for $n\ge0$, then
$Y\cap\Int_V D\ne\varnothing$.
\end{proposition}

\begin{proof}
If $A=V$, then $T=L$ and $D=V$. Otherwise
Lemma~\ref{lem:visit} gives $C\setminus A\ne\varnothing$.
For each $u\in C\setminus A$ write $U=D_uT$ and choose
$w\in Y\cap\Int_V D_U$ by Lemma~\ref{lem:openvelocity}.
For a bounded open ball $B$ about $w$ in $D_U$, the local formula
at $u$ gives $u+\delta B\subset D$ for all small $\delta>0$.
Since $Rw=0$, we obtain $u+\delta w\in R^{-1}W\cap\Int_V D\subset C$.
If $K\ne W$, we may take $u\in K\setminus W\subset C\setminus A$,
since $A\cap Y=W$. Then $u+\delta w\in Y$, as required.

Suppose $K=W$. In this case $C\cap(A+Y)=A$, since $C$ is invariant
under translations by $A$ and $C\cap Y=K$. The image of $C$ in
$V/(A+Y)$ is a nonzero pointed polyhedral cone. Indeed if $x,y\in C$
have opposite images then $x+y\in A$, whence $-x\in C$ and $x\in A$.
We can therefore choose a linear form $s$ on $V$ such that
\[ s(A+Y)=0,\qquad s(x)>0\quad(x\in C\setminus A). \]
Thus on $V/A$ all invariant rays of $\bar T$ lie in the
open half-space $s>0$, by Lemma~\ref{lem:visit}. The idea is
to perturb $\bar T$ so that one of these rays attracts nearby
rays. This will force a second invariant ray, whose existence
we can rule out using a tangent map.

We use the same letter for the induced form on $V/A$. Since
$RA\subset A$, the map $R$ also induces a map $\bar R$ on $V/A$.
Choose $v\in C\cap\Int_V D$ with $s(v)=1$ by the preceding construction.
In particular $\bar R\bar v=0$.

\step{Two invariant rays}
The homogeneous homeomorphism
$F_\epsilon=(\id+\epsilon\bar v s)\circ\bar T$ of $V/A$, for
$\epsilon>0$, preserves the positive ray through $\bar v$. Near
this ray its action in the affine section $s=1$ is
\[ \bar v+z\longmapsto \bar v+\frac{(\id+\bar R)z}{1+\epsilon},\qquad z\in\ker s, \]
since $T=L$ near $v$ and $sR=0$. For any Euclidean norm $|\cdot|$
on $\ker s$ the new norm $|z|_\epsilon^2=|z|^2+4\epsilon^{-2}|\bar R z|^2$
makes this a contraction, since $\bar R^2=0$ gives
$|\bar R z|_\epsilon\le\epsilon |z|_\epsilon/2$.

Extend this norm by making $\bar v$ a unit vector orthogonal to
$\ker s$. On the corresponding unit sphere a small open cap about
$\bar v$ maps into itself under the action on rays. Its complement
is a closed ball mapped into itself by the inverse action. Brouwer's
fixed point theorem gives a second invariant ray.

\step{Excluding the second ray}
Let $\epsilon$ tend to zero and normalize a point $\bar x$ on each of
these second rays in a single fixed norm. Pass to a subsequence with
$\bar x\to\bar u$ and lift through a fixed complement of $A$, so
$x\to u$. By continuity the ray of $\bar u$ is invariant under
$\bar T$. Lemma~\ref{lem:visit} implies $u\in C\setminus A$.
We have
\begin{equation}\label{eq:secondray}
 Tx+\alpha v=\lambda x+a,\qquad a\in A,\quad \lambda>0,\quad
 \alpha=\epsilon s(Tx)>0 ,
\end{equation}
where the last inequality holds eventually since $s(Tu)=s(u)>0$.

The limit ray may be the ray through $\bar v$. In either case
we use only the tangent $U=D_uT$ at the limit point. Write $H$
for its velocity. The function $h=H-R$
is nonnegative and coordinatewise sublinear. It vanishes on $C$.
Indeed $D\subset D_U$ by subadditivity of $e$, so every orbit free
for all time under $T$ remains so under $U$. In particular $h$ is
unchanged by translations by $A$. For $x$ near $u$ we have $Ux=Tx$,
since $Uu=Tu$ and $u\in A(U)$. Invariance of $H$ under $U$ gives
\[ \lambda h(x)=h(Ux+\alpha v)\le h(Ux)=h(x)-Re(x). \]
Thus $0\le e(x)\le Re(x)\le(1-\lambda)h(x)$. If $\lambda\le1$,
applying $s$ to \eqref{eq:secondray} gives
\[ (1-\lambda)s(x)+\alpha=-s(e(x))\le(1-\lambda)\norm{s}_*\norm{h(x)}, \]
where $\norm{s}_*$ is the dual norm. This is impossible since
$s(x)\to s(u)>0$ and $h(x)\to0$.

Consequently $\lambda>1$ and $e(x)=0$. Projecting
\eqref{eq:secondray} gives $(\lambda-1)\bar x=\bar R\bar x+\alpha\bar v$.
Applying $\bar R$ gives $\bar R\bar x=0$, so $\bar x$ lies on the
original ray through $\bar v$, a contradiction.
\end{proof}

\section{Facet reflections and the degree gap}\label{sec:open}

Assume \eqref{eq:small} and \eqref{eq:support} and fix
$w\in Y\cap\Int_V D$. Since the long free intervals of
\eqref{eq:window} lie in the future, we first bound motion
backwards from a point with a free past. Define
\[ \cB=\{x:\norm{T^{-n}x}=O_x(1+n)\},\qquad \cV=R\cB . \]
By subadditivity and the lower support these are convex cones.
The first is invariant under $T^{\pm1}$, contains $C$ and is
saturated under $A$. Given $r\in-K$, add a large multiple of $w$
to any lift of $r$ to obtain a point of $\Int_V D$ with a free past.
Thus $\cV\supset-K$ and $\cB$ contains the nonempty open set
\[ \Omega=\{x\in\Int_V D:-Rx\in\Int_Y K\}. \]
Using reflections we first prove $\cV=Y$. We then use the tangent
bounds to extend the estimate from one point in each fiber of $R$
to the entire fiber.

\subsection{Reflections in the facets of the cone}

During each interval of free steps the vector $Rx$ is constant.
At a facet the tangent map relates the velocities in the distant
past and the distant future by a lattice reflection.

For a facet of $K$ choose an inward normal $a\in Y^*$ and
a point $u$ in its relative interior. Write $U=D_uT$. Since
$u$ is fixed, $U$ inherits \eqref{eq:small} and \eqref{eq:support}.
On $Y$ the free cone of $U$ is the tangent half-space
$K_U=\{r\in Y:a(r)\ge0\}$.

The point $u$ may lie in $A$, so we prove the linear bound for
$U$ directly. By \eqref{eq:window} every integral orbit of $U$
has arbitrarily late free steps.
At a free step with $r=Rx$, either $r\in K_U$ and the future is free,
or $-r\in K_U$ and the past is free since $x-jr\in D_U$ for $j\ge0$.
If no such future occurs, the pasts of arbitrarily late steps cover the
forward orbit. Thus all integral orbits are eventually free. Testing
at $\pm e_i$ gives $\Lip(U^n)=O(1+n)$ for $n\ge0$.

\begin{lemma}\label{lem:wall}
Let $U$ satisfy the hypotheses of Theorem~\ref{thm:gap} and
\eqref{eq:support}. Suppose $\Lip(U^n)=O(1+n)$ for $n\ge0$
and $K_U=\{r\in Y:a(r)\ge0\}$ for a nonzero $a\in Y^*$.
There is a linear reflection $S$ of $Y$ fixing $\ker a$ pointwise
and preserving $R\Z^p$ such that for each $x\in D_U$ there exists
$k\in\Z$ with $RU^k x=SRx$. For $a(r)<0$ we have $Sr\ge r$
and $Sr\ne r$.
\end{lemma}

\begin{proof}
Consider the minimum $P_U$ in \eqref{eq:minimum}. Every form
defining a coordinate of $P_U-\id$ is nonpositive on the half-space
$a\ge0$, hence is a nonpositive multiple of $a$. It follows that
\[ P_U(r)=r+h(-a(r))_+,\qquad h\in Y,\quad h\ge0 . \]
For $x\in D_U$ with $a(Rx)<0$, invariance of the velocity along
the free past gives $H(x)=H(x-jRx)$ for $j\ge0$. Since
$-Rx\in\Int_Y K_U$, \eqref{eq:minimum} gives $H(x)=P_U(Rx)=SRx$
with $S=\id-ha$.

The set of such $x$ has nonempty interior by \eqref{eq:interior}.
On an open subset $H=RU^n$ for fixed $n$ by Lemma~\ref{lem:tails}.
Taking a full-dimensional piece of $U^n$ gives $SR=RM$ for an
integral unimodular matrix $M$. Thus $S(R\Z^p)=R\Z^p$ and
$\det S=1-a(h)=\pm1$. Since $S$ maps $a<0$ into $a\ge0$, we have
$a(h)=2$ and $S^2=\id$.

For $x\in D_U$ with $a(Rx)<0$ we may now take any sufficiently
large $k$. Suppose $a(Rx)>0$. Then every future step is free, so
$H(x)=Rx$. By Lemma~\ref{lem:reverse} we can apply
Lemma~\ref{lem:tails} to $U^{-1}$ with $-R$. Thus all steps
sufficiently far in the past are free. Indeed a free backward step
from $z$ lands at $z-Rz$, from which the forward step is free.
Choose $y=U^k x$ so far back that $y-jRy\in D_U$ for all $j\ge0$.
Dividing by $j$ and passing to the limit gives $-Ry\in K_U$, so
$a(Ry)\le0$. Equality would give $H(y)=Ry$, contradicting $H(y)=Rx$.
Consequently $Rx=H(y)=SRy$, and applying $S$ gives $Ry=SRx$.
For $a(Rx)=0$ take $k=0$.
\end{proof}

We now transfer the reflections from the tangents to $T$.
Let $G$ be the group generated on $Y$ by these reflections.
For $x\in\cB$ the limit $P^-(x)=\lim_n T^{-n}x/n$ exists by the
individual-orbit argument in \eqref{eq:velocity} for $T^{-1}$ and $-R$.
It is invariant, subadditive and at least $-Rx$. We claim
\begin{equation}\label{eq:transport}
 G\cV=\cV,\qquad -gRx\le P^-(x)\qquad(x\in\cB,\ g\in G).
\end{equation}
Indeed take one generator $S$ and the corresponding $u,U$.
For $t$ large, $z=x+tw$ lies in $D\subset D_U$. Choose $k$ by
Lemma~\ref{lem:wall}, so $RU^k z=SRx$. Since $k$ may depend on $z$,
we choose $b$ after fixing $k$, large enough that the tangent formula
for $T^k$ is exact at $u+z/b$. Then $x'=T^k(bu+z)=bu+U^k z$.
Since $bu+tw$ is fixed, $x'\in\cB$, $Rx'=SRx$ and
$P^-(x')\le P^-(x)$. Iteration gives \eqref{eq:transport}.

\subsection{Prescribing the velocity}

\begin{proposition}\label{prop:allvelocities}
Suppose $T$ satisfies \eqref{eq:small} and \eqref{eq:support}
and $Y\cap\Int_V D\ne\varnothing$. Then $R\cB=Y$.
\end{proposition}

\begin{proof}
If $K=Y$, then $\cV=Y$ since $-K\subseteq\cV$. Otherwise consider
the \emph{polar cone}
\[ \cH=\{\alpha\in Y^*:\alpha(\cV)\le0\} \subset K^\vee=\{\alpha\in Y^*:\alpha(K)\ge0\}. \]
By \eqref{eq:transport}, $\cH$ is invariant under pullback by $G$.
We show that $\cH$ has no rational direction but would contain
one if nonzero.

\step{No rational direction}
Suppose $0\ne\alpha\in\cH$ is rational. Rescale it to be integral on
$R\Z^p$. Take an integral $x\in\Omega$, possible by openness and
homogeneity. All $x_j=T^j x$ are interior to $\cB$, so $r_j=Rx_j$
are interior to $\cV$ and $\alpha(r_j)\le-1$. For
$m=\lfloor N/2\rfloor$ take a free step $m/2\le j<m$, using
\eqref{eq:window} and integrality. With $z_j=\sum_{i=0}^{j-1}r_i$ we have
\[ x_j\in D,\qquad \norm{x_j-z_j}=o(N),\qquad \alpha(z_j)\le-j . \]
An open ball about $w$ lies in $D$. Thus $z_j-x_j+c_Nw\in D$ for
some $0\le c_N=o(N)$. Adding $x_j$ gives $z_j+c_Nw\in K$, contradicting
$\alpha(K)\ge0$.

\step{Forcing a rational direction}
Index the facets of $K$ by $i$, with rational inward normals $a_i$
and reflections $S_i$. For an index set $I$ write
$D_I=\operatorname{span}\{a_i:i\in I\}$ and $G_I=\langle S_i:i\in I\rangle$.
Suppose $\cH\ne0$. Since the normals generate $K^\vee$, we can
choose $I$ minimal with $\cH\cap D_I\ne\{0\}$. Fix a nonzero
$\alpha$ in this intersection and delete one index from $I$ to obtain $J$.

We claim that $G_J$ is finite. Otherwise some coordinate form
$b=e_k^*|_Y$ has unbounded orbit under pullback by $G_J$, since
these forms span $Y^*$ and the group preserves a lattice.
Choose $g_n\in G_J$ with $\norm{g_n^*b}\to\infty$. For every
$x\in\cB$, \eqref{eq:transport} gives $(-g_n^*b)(Rx)\le(P^-(x))_k$.
Thus any limit point of $-g_n^*b/\norm{g_n^*b}$ belongs to $\cH$.
It lies in $D_J$ since $S_j^*-\id$ has image $\R a_j$ and hence
$g_n^*b-b\in D_J$. This contradicts minimality.

Averaging over pullbacks by $G_J$ gives a rational projection $P_J$
killing $a_j$ for $j\in J$, since $S_j^*a_j=-a_j$. Thus
$\dim P_J(D_I)\le1$. Yet $P_J\alpha\in\cH$ is strictly positive
at $w\in\Int_Y K$, as is each term in the average. Hence $P_J(D_I)$
is a rational line meeting $\cH$ in a nonzero ray, a contradiction.

We conclude $\cH=0$, so $\cV$ is dense in $Y$ by separation.
Convexity gives $\cV=Y$ by the simplex argument in the proof of
Proposition~\ref{prop:ray}.
\end{proof}

\subsection{Extending the bound to all starting points}

\begin{lemma}\label{lem:global}
Under the hypotheses of Proposition~\ref{prop:interior}, $T$ has
at most linear growth in both time directions.
\end{lemma}

\begin{proof}
Propositions~\ref{prop:interior} and~\ref{prop:allvelocities} give
$w\in Y\cap\Int_V D$ and $R\cB=Y$.
Take $z\in\Omega\subset\Int_V\cB$ and choose
$z'\in\cB$ with $Rz'=-Rz$. Then $x=z+z'\in\Int_V\cB\cap\ker R$. For $t$ large, $tw-x$
lies in $D\cap\ker R$ and is fixed. Thus $w\in\Int\cB$.
Since $C\subset\cB$, subtracting a small multiple of $w$ within $C$
gives $\ri C\subset\Int\cB$.

We show that every $u\in C\setminus A$ is interior to $\cB$.
For $U=D_uT$, Lemma~\ref{lem:openvelocity} gives a dense set of $x$
such that $U^n x/n\to y\in Y\cap\Int_V D_U$. Then
$u+\epsilon y\in R^{-1}W\cap\Int_V D\subset\ri C$ for small $\epsilon>0$.
Fix such an $\epsilon$. For some large $n$ we have
$u+(\epsilon/n)U^n x\in\Int\cB$. By convexity $u+tU^n x\in\cB$
for $0\le t\le\epsilon/n$. For sufficiently small $t>0$ the local
formula gives $T^n(u+tx)=u+nRu+tU^n x\in\cB$ since $Ru\in A$.
Invariance gives $u+tx\in\cB$. This holds for
directions $x$ in a dense set, so we may choose finitely many of them
whose convex hull contains zero in its interior. Taking a common $t>0$
proves $u\in\Int\cB$.

By Lemma~\ref{lem:visit} every invariant ray lies in the interior
of the invariant closed convex cone $Q=\cl(\pi\cB)$. If $Q$ were
proper, choose $v\in\Int Q$ and a complementary hyperplane to
$\R v$. In coordinates $z+tv$ with $z$ in this hyperplane,
$Q$ has the form $t\ge f(z)$ for a finite sublinear function $f$,
since $v\in\Int Q$ and $-v\notin Q$. Subtracting $f(z)$ from $t$
and normalizing identifies the complement of $\Int Q$ on the
unit sphere with a closed hemisphere. Brouwer's theorem on this
invariant ball would give an invariant ray outside $\Int Q$.

Thus $Q=V/A$. By convexity $\pi\cB=V/A$, so $\cB=V$ by saturation.
Testing at $\pm e_i$ gives $\mathcal L_{-n}=O(1+n)$ for $n\ge0$.
Lemma~\ref{lem:reverse} for $T^{-1}$ with support $\id-R$ gives
the forward bound.
\end{proof}

\subsection{The quadratic gap}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Under \eqref{eq:small} we prove by induction on $\operatorname{codim}_V A(T)$
that some positive power admits a supporting shear and that
$\Lip(T^j)=O(1+|j|)$ for all $j\in\Z$. Both conclusions for a positive
power imply them for $T$. Passage to a power preserves \eqref{eq:small}
and cannot increase the codimension.

Pass to the power in Proposition~\ref{prop:ray} and call it $T$.
If $T$ is a shear we are done. This includes the case of codimension
zero. Otherwise take $u\notin A$ with $Tu-u\in A$. Since
$A(D_uT)\supsetneq A$, induction gives a supporting shear for a
power of $D_uT$. The inequalities $(D_uT)^j\le T^j$ for all
$j\in\Z$ give the same support for the corresponding power of $T$.

Pass to this power and use $T,A,C$ for the resulting map, space
and cone. For each $u\in C\setminus A$, induction now gives the
linear bound for $D_uT$, since $A(D_uT)$ strictly contains the
present $A$. Lemma~\ref{lem:global} completes the induction.

If the quadratic lower bound fails, \eqref{eq:small} holds for
the original map or its inverse. Thus we have a two-sided linear
bound and a supporting shear $\id+R$ for some $U=T^{h_0}$,
negating $R$ if we used the inverse. If $R=0$, $U=\id$ by
Section~\ref{sec:gap} and we take $w=0$. Otherwise Lemma~\ref{lem:openvelocity}
gives a nonempty open subset of $RV$ where $U$ agrees locally
in $V$ with $\id+R$. Since $RV$ is rational, we can scale a rational
point of this set to an integral $w$. Homogeneity gives the same
local formula at $w$ and $R^2=0$ gives $Uw=w$.

For $R\ne0$, testing $U^n\ge\id+nR$ at both signs of a basis
vector outside $\ker R$ gives $\mathcal L_{h_0n}\gg|n|$ for large
$|n|$. Composing with fixed powers extends the bound to all
residues. A unipotent Jordan block of size three attains quadratic
growth by the entry $\binom n2$ in its $n$th power.

Fix $v=T^r x$. The first differences of $U^n v$ are nondecreasing
by \eqref{eq:mono}. For the matrices $M_1,\ldots,M_m$ of
Lemma~\ref{lem:reverse}, continuity gives $U^n v=M_j^{-1}(\id+nR)M_i v$
for some $i,j$ at each $n\in\Z$. The graph of each coordinate
sequence $(a_n)$ thus lies on at most $m^2$ lines. Each line
contains at most two points $(n,a_n)$ with $a_{n+1}-a_n>a_n-a_{n-1}$,
since three collinear points force a convex sequence to be affine
between the outer two. Hence the first differences change at most
$2pm^2$ times, uniformly in $x,r$, which also gives the affine tails.
\end{proof}

\subsection{Newton polytopes on arithmetic progressions}

In Theorem~\ref{thm:gap} the onset of affine behavior can depend on
$x$, as in Example~\ref{ex:intercept}. We now give a formula valid
for all $x$ at once.

\begin{proposition}\label{prop:paths}
In the first two cases of Theorem~\ref{thm:gap}, take $h_0$ as in its
proof. Fix $0\le r<h_0$ and $\varepsilon=\pm1$. There are finitely
many integral matrix pairs $(P_i,Q_i)$ and an integer $n_0$ such that
\[ T^{\varepsilon h_0n+r}x=\max_i (P_i+nQ_i)x\qquad(x\in V,\ n\ge n_0). \]
For each such $x,n$ some index attains the maximum in all coordinates.
\end{proposition}

\begin{proof}
Let $U=T^{h_0}$ with supporting shear $\id+R$. Fix a finite complete
fan on whose cones $T^r$ is linear. On the interior $D$ of a maximal
cone write $T^r x=Px$.
For two cones $C_i,C_j$ of Lemma~\ref{lem:reverse} set
$A(n)=M_j^{-1}(\id+\varepsilon nR)M_iP$. For $x\in D$ with $Px\in C_i$,
\[ U^{\varepsilon n}Px\in C_j\quad\Longleftrightarrow\quad A(n)x\in C_j. \]
Indeed the forward implication follows from the lemma. Conversely,
$B(A(n)x)=(\id+\varepsilon nR)B(Px)=B(U^{\varepsilon n}Px)$,
so $A(n)x=U^{\varepsilon n}Px$ by injectivity of $B$.

For each triple $(D,C_i,C_j)$, the conditions $x\in D$, $Px\in C_i$,
$A(n)x\in C_j$ are strict linear inequalities in $x$ with coefficients
polynomial in $n$. Their feasibility is eventually constant. Indeed,
the coefficients of the first variable have fixed signs for large $n$.
We keep inequalities independent of that variable and compare each
lower bound with each upper bound, clearing denominators. Repeating
this elimination leaves only polynomial sign tests.

For fixed $n$ these open sets in $V$ have dense union since
$T^r$ and $U^{\varepsilon n}T^r$ are homeomorphisms. For each feasible
triple the iterate agrees with $A(n)$ on an open set, so coordinatewise
convexity gives $A(n)x\le T^{\varepsilon h_0n+r}x$ everywhere.
By density the finitely many closed sets of equality cover $V$.
This gives the assertion once the list of feasible triples stabilizes.
\end{proof}

For recurrent sequences of nonzero Laurent polynomials over $\Q$,
Garoufalidis \cite[Definition~1.1 and Theorem~1.1]{Gar} states that the
Newton polytopes are eventually convex hulls of finitely many points
moving affinely on residue classes. In the next corollary the step
depends only on $F$. We work over any field and assume no recurrence.

\begin{corollary}\label{cor:vertices}
In the first two cases of Corollary~\ref{cor:laurent}, take $h_0$
from Proposition~\ref{prop:paths} for $T_F$. For every nonzero polynomial
$P$ in the initial variables, each sign $\varepsilon=\pm1$ and each
$0\le r<h_0$, the vertex set of the Newton polytope of
$P\circ F^{\varepsilon h_0 n+r}$ is $\{a_i+nb_i:1\le i\le s\}$
for all sufficiently large $n$, with fixed integral vectors $a_i,b_i$.
\end{corollary}

\begin{proof}
Write $j=\varepsilon h_0n+r$. By Lemma~\ref{lem:weights} and
Proposition~\ref{prop:paths}, for all large $n$ we have
\[ h_{P\circ F^j}(v)=h_P(T_F^j v)=\max_{i,\,\alpha\in\supp P}\langle (P_i+nQ_i)^{\mathsf T}\alpha,v\rangle. \]
Indeed $\alpha\ge0$ and one $i$ realizes all coordinates of $T_F^j v$.
After removing repetitions the paths are distinct for large $n$.
A vector is a vertex precisely when its form strictly exceeds all
others somewhere. As above, feasibility eventually stabilizes for each path.
\end{proof}

By Example~\ref{ex:intercept}, the Newton polygon of $x_n$ for $n\ge3$
has vertices $(1-n,n)$, $(n-3,2-n)$ and $(1-n,2-n)$. The first two
span an edge with primitive outward normal $(n-1,n-2)$, so the normal
fan varies along every arithmetic progression.

\section{The Galois group of the cover}\label{sec:galois}

We recover the Galois group from the action of the reflection group on weights.

\subsection{The chamber of velocities}

Let $U$ be as in Section~\ref{sec:linear} with $\Lip(U^{\pm n})=O(1+n)$.

\begin{proposition}\label{prop:chamber}
The facet reflections of $K_U$ from Lemma~\ref{lem:wall} generate a
finite group $\mathcal W$ on $Y$. The orbit of $y$ meets $K_U$
only at the minimum velocity \eqref{eq:minimum}, given by
\[ P_U(y)=\max_{s\in\mathcal W}sy\qquad(y\in Y). \]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:openvelocity} gives $w\in Y\cap\Int_V D_U$.
The backward bound gives $\cB=V$ for $T=U$. Applying
\eqref{eq:transport} to lifts of both signs of a basis of $Y$
bounds all matrices of $\mathcal W$. They preserve $R\Z^p$,
so $\mathcal W$ is finite.

For a generating reflection $S$ choose $x$ with $Rx=y$ and $H(x)=P_U(y)$.
As $H$ is invariant, subadditive and zero on fixed points, the proof of
\eqref{eq:transport} gives $Rx'=Sy$ with $H(x')\le H(x)$.
Thus $P_U(Sy)\le P_U(y)$, with equality since $S^2=\id$.
A maximizer of the coordinate sum on the orbit lies in $K_U$, since
reflection across a violated facet increases the sum by Lemma~\ref{lem:wall}.
Now $P_U$ fixes $K_U$, is constant on orbits and dominates $\id$,
proving both assertions.
\end{proof}

\subsection{The action on characters}

Assume the coordinates satisfy linear recurrences. Use the notation
of Theorem~\ref{thm:cover} and identify $K$ with $\Phi^*K$. For the
exponent matrix $N$ of $M$ let $\iota v=N(0,v)$ and $Y=\iota\R^r$.
Thus $(\iota v)_i=\langle\gamma_i,v\rangle$ for the $t$ exponent
$\gamma_i$ of $M_i$.

Let $(0,v_0)$ be the weight of Theorem~\ref{thm:cover}
and $w_0=\iota v_0$. Set $U=T_{F^q}$, $\Theta=T_\Phi$ and
$J(\zeta,v)=(\zeta,v+B^{\mathsf T}\zeta)$, the weight map of
$\Lambda$. Lemma~\ref{lem:weights} gives $U^j\Theta=\Theta J^j$
for $j\in\Z$. Near $(0,v_0)$ we have $\Theta=N$, since each
$\Phi_i$ is Laurent in $t$ with a single leading monomial.
As $J$ fixes $(0,v_0)$, each $U^j$ agrees near $w_0$ with
\[ NJ^jN^{-1}=\id+jR,\qquad R=N(J-\id)N^{-1}. \]
Thus $R$ is integral, $R^2=0$, $\operatorname{im}R=Y$ and
$w_0\in Y\cap\Int_V D_U$ with $V=\R^d$. Convexity gives
\eqref{eq:support}. Theorem~\ref{thm:cover} and
Lemma~\ref{lem:weights} give the linear growth bound for $U$.

\begin{theorem}\label{thm:galois}
The Galois group of $\Q(z,t)/K$ is isomorphic to the group $\mathcal W$
of Proposition~\ref{prop:chamber} for $U=T_{F^q}$. It is a finite
Weyl group of rank at most $r$, and of rank $r$ under \eqref{eq:ring}.
Moreover, the weight map in Theorem~\ref{thm:slope} satisfies
\[ T_\Phi(0,v)=P_U(\iota v)=\max_{s\in \mathcal W}s\iota v . \]
\end{theorem}

\begin{proof}
Let $\mathcal G$ be the Galois group. If $r=0$, then $\Phi=M$
is unimodular and both groups are trivial. For $r>0$ we follow
\cite[\S\S3.2 and~4.2--4.3]{FeiT} in separating orbits by traces of squares.

\step{The Galois action}
For $\gamma\in\Z^r$ write $\chi_\gamma=z^{B\gamma}$. The recurrence
roots of the coordinates at step $q$ generate the group of all
$\chi_\gamma$, since the $\gamma_i$ generate $\Z^r$ by unimodularity
of $N$. Each $g\in\mathcal G$ therefore acts by
$g(\chi_\gamma)=\chi_{A_g\gamma}$ for some $A_g\in\operatorname{GL}_r(\Z)$.
This action is faithful by Lemma~\ref{lem:split}.

Vandermonde inversion shows that $g$ permutes the summands of
\eqref{eq:rat-expansion} for $x_i$ with their roots. Thus
$g(M_i)\in\Q(z)^\times t^{A_g\gamma_i}$, whence
$g(t^\gamma)\in\Q(z)^\times t^{A_g\gamma}$ by unimodularity of $M$.

\step{The fibers on weights}
Let $p(v)=\Theta(0,v)$ and
$\Gamma=\{A_g^{\mathsf T}:g\in\mathcal G\}$. Each coordinate
of $p$ is the support function of the $t$ exponents of $\Phi_i$,
so $p$ is constant on $\Gamma$-orbits. Conversely, if
$p(v)=p(v')$, the weights at $(0,v)$ and $(0,v')$ agree on $K$
by Lemma~\ref{lem:weights}. Choose $\alpha\in\Z^r$ separating
the union of the two orbits by dot product. The trace of $t^{2\alpha}$
to $K$ has weight $2\max_{g\in\mathcal G}\langle\alpha,A_g^{\mathsf T}v\rangle$
at $(0,v)$. Indeed it is a sum of squares of nonzero rational functions
over $\Q$, so their leading forms cannot cancel. The maxima for
$v$ and $v'$ agree, forcing the orbits to meet.

\step{Comparison with the velocity}
Choose $\zeta$ with $B^{\mathsf T}\zeta=v$ and let $x=N(\zeta,0)$.
Then $Rx=\iota v$. For large $b$, $\Theta(\zeta,bv_0)=x+bw_0$,
so $U^n(x+bw_0)=\Theta(\zeta,bv_0+nv)$. Divide by $n$ and let
$n\to\infty$. By homogeneity and \eqref{eq:minimum},
$p(v)=H(x+bw_0)=P_U(\iota v)$. Thus $\iota\Gamma\iota^{-1}$ and
$\mathcal W$ have the same orbits by Proposition~\ref{prop:chamber}.
For $h$ in either group, the subspaces $\ker(h-s)$ as $s$ runs
over the other group cover $Y$. One must equal $Y$, so the groups
coincide. The isomorphism is $g\mapsto\iota A_{g^{-1}}^{\mathsf T}\iota^{-1}$.

\step{The rank}
Choose a $\mathcal W$-invariant inner product on $Y$. The primitive
normals in $R\Z^d$ to the reflecting hyperplanes span $(Y^{\mathcal W})^\perp$,
on which $\mathcal W$ acts faithfully. The group permutes these normals.
For two such normals $\alpha,\beta$, primitivity gives $\alpha-s_\beta\alpha\in\Z\beta$,
where $s_\beta$ is the reflection normal to $\beta$. Thus they form a reduced
crystallographic root system, possibly empty, with Weyl group $\mathcal W$
\cite[Ch.~VI, \S2, Proposition~9]{Bourbaki}.

Under \eqref{eq:ring}, Lemma~\ref{lem:hankel} applied to the coordinates
at step $q$ gives integrality of the roots and their inverses over
every height-one localization of $A$. The same holds for $\chi_\gamma$
and $\chi_\gamma^{-1}$. Since $A$ is Krull, $\chi_\gamma\in K$ implies
$\chi_\gamma\in A^\times=\{\pm1\}$, forcing $\gamma=0$.
If $Y^{\mathcal W}\ne0$,
the average of the $A_g$ is nonzero since its transpose projects onto
$\iota^{-1}Y^{\mathcal W}$. Clearing denominators in a nonzero column
would give $0\ne\gamma\in\Z^r$ fixed by all $A_g$, contradicting this implication.
\end{proof}

By Theorem~\ref{thm:galois}, the Newton polytope of $\Phi_i$ in $t$ over $\Q(z)$ is
$\operatorname{conv}\{A_g\gamma_i:g\in\mathcal G\}$.

\subsection{The constant term in the slope formula}

Under \eqref{eq:ring} distinct characters $\chi_\gamma$ have distinct
moduli almost everywhere. We use this to isolate the dominant summand.

\begin{theorem}\label{thm:constant}
Assume \eqref{eq:ring} and suppose the coordinates satisfy linear
recurrences. Take $w=w_{\varepsilon,a}$ as in Theorem~\ref{thm:slope}.
For each $f\in K^\times$ there are $b\in L^2(\T^d)$ and $\delta>0$ such that
\[ \int_{\T^d}\left|\log|\sigma^{\varepsilon qn+a}f|-n h_f(w)-b\right|\,d\mu=O_f(n^{-\delta}). \]
The integrand tends to zero almost everywhere. The constant term is
$\int b\,d\mu$. If $f$ satisfies a recurrence and $\sigma^j f\ne f$ for
all $j>0$, then $h_f(w)>0$ almost everywhere and the slope is positive.
\end{theorem}

\begin{proof}
If $r=0$, then $F^q=\id$ and $w=0$, so take
$b=\log|\sigma^a f|\in L^2$ by Theorem~\ref{thm:slope}.

\step{Separation of moduli}
Assume $r>0$. For $0\ne\gamma\in\Z^r$ let $P(x,u)=\sum_{i=0}^m p_i(x)u^i$ be
the monic minimal polynomial of $\chi=\chi_\gamma$ over $K$.
By the proof of Theorem~\ref{thm:galois}, $\chi\notin K$ and the roots
and their inverses are integral over every height-one localization of $A$.
Thus $p_i\in A\subset L$ and $p_0\in A^\times=\{\pm1\}$.

We claim that $D(x)=\operatorname{Res}_u(P(x,u),u^m P(x^{-1},u^{-1}))$
is nonzero. Otherwise irreducibility gives
$u^mP(x^{-1},u^{-1})=p_0P(x,u)$, so the union of the supports of the
nonzero $p_i$ is symmetric about zero. Since the roots are characters
in $z$, each $p_i\circ\Phi$ depends only on $z$. By Lemma~\ref{lem:weights},
$h_{p_i}(w_0)=0$ for $p_i\ne0$, so by symmetry every exponent in the
union has weight zero at $w_0$. For $p_i\ne0$, both $p_i\circ M$ and $p_i\circ\Phi$
equal their common leading form at $(0,v_0)$ by Theorem~\ref{thm:cover}.
Hence $P(M,u)$ splits over $\Q(z,t)$. The unimodular substitution $M$
identifies $K$ with this field, contradicting $\chi\notin K$.

On $\T^d$ the roots $\rho_1,\ldots,\rho_m$ of $P$ are uniformly bounded
since $P$ is monic with Laurent coefficients. As $x^{-1}=\bar x$,
$D(x)=\prod_{i,j}(1-\rho_i\overline{\rho_j})$. On any sheet the
factor $1-|\chi|^2$ gives $|D(x)|\ll_\gamma h$ if $|\log|\chi||<h<1$.
After a monomial shift, the negative moment estimate in the proof
of Lemma~\ref{lem:exp-sum} applies to $D$. Thus for some $\eta_\gamma>0$
\[ \mu\{x:|\log|\chi||<h\}\ll_\gamma h^{\eta_\gamma}\qquad(0<h<1). \]

\step{The dominant term}
If $f$ satisfies a recurrence, \eqref{eq:rat-expansion} applied to $\sigma^a f$
gives $\sigma^{\varepsilon qn+a}f=\sum_i c_i\lambda_i^n$ on the cover,
with $c_i\ne0$ and distinct characters $\lambda_i$. By the estimate for
their ratios, a unique $k=k(x)$ maximizes $|\lambda_i|$ almost everywhere. As in
Theorem~\ref{thm:slope}, $h_f(w)=\log|\lambda_k|$. Set $b(x)=\log|c_k|$.
The proof of Lemma~\ref{lem:exp-sum} gives a positive moment for each
$c_i^{\pm1}$, so $b\in L^2$. The Galois group permutes the roots
by Lemma~\ref{lem:hankel}, hence the pairs $(c_i,\lambda_i)$ by
Vandermonde inversion. Thus $b$ is independent of the sheet.

Let $E_n$ be the set where two of the $\log|\lambda_i|$ differ by less
than $n^{-1/2}$ or some $|\log|c_i||$ exceeds $\sqrt n/4$.
The separation estimate and Markov's inequality give
$\mu(E_n)\ll_f n^{-\eta/2}+e^{-c\sqrt n}$ for some $\eta,c>0$.
Off $E_n$ we have $|c_i\lambda_i^n|\le e^{-\sqrt n/2}|c_k\lambda_k^n|$
for $i\ne k$, so the integrand is $O_f(e^{-\sqrt n/2})$.
Almost every $x$ eventually lies outside $E_n$ since the gaps are positive
and the coefficient logarithms finite. Theorem~\ref{thm:slope} and $b\in L^2$
give a uniform $L^2$ bound, so the integral over $E_n$ is $O_f(n^{-\eta/4})$
by Cauchy--Schwarz.

The product of the $\lambda_i$ is a Galois-invariant character, hence $1$.
Unless $\sigma^q f=f$, some root is nontrivial, so separation gives
$|\lambda_k|>1$ almost everywhere. For general $f$, subtract the expansions
for its polynomial numerator and denominator, which both satisfy recurrences.
\end{proof}

\Needspace{6\baselineskip}
\begin{example}\label{ex:constant}
For the recurrence in Example~\ref{ex:first} we have, for some $\delta>0$,
\[ m_x(x_n)=C\,|n-\tfrac12|-2\kappa+O(|n|^{-\delta}),\qquad |n|\to\infty, \]
where $C$ is Hone's slope \cite[Theorem~2.2]{Hone} and $\kappa=m_x(1+x_0+x_1)$.

The shift is a mutation followed by a swap, with coprime exchange
polynomials $1+x_0^2,1+x_1^2$. Thus \eqref{eq:ring} holds as in
Example~\ref{ex:sharp}. Write $s=x_1/x_0$. On $\T^2$ the sum $s+s^{-1}$
is real, so $J=s+s^{-1}+(x_0x_1)^{-1}$ is nonreal almost everywhere.
Hence $z+z^{-1}=J$ has a unique root with $|z|>1$.
Since $z^nt$ is dominant as $n\to+\infty$, Theorem~\ref{thm:constant}
applied to $x_0$ with $q=1$ gives $m_x(x_n)=nC+B+O(n^{-\delta})$,
where $C=\int\log|z|\,d\mu$ and $B=\int\log|t|\,d\mu$.

Swapping $x_0,x_1$ fixes $z$ and sends $t$ to $z^{-1}t'$.
Since $tt'=1/(J^2-4)$, we obtain $2B=-C-m_x(J^2-4)$.
The numerator of $J^2-4$ is $((x_0+x_1)^2+1)((x_0-x_1)^2+1)$,
and each of its four linear factors has measure $\kappa$ by rotation.
Thus $B=-C/2-2\kappa$. The swap sends $x_n$ to $x_{1-n}$, giving
the formula in both directions.

Let $X,Y,Z$ be independent variables. Let $E$ be the elliptic curve
of conductor $15$ with affine model $(1+X)^2(1+Y)^2=XY$, and let
$\chi_{-3}$ be the nontrivial Dirichlet character modulo $3$. Then
\[ C=m((1+X)(1+Y)+Z)=-2L'(E,-1),\qquad \kappa=\frac{3\sqrt3}{4\pi}L(\chi_{-3},2). \]
Indeed, Jensen's formula in a third variable $u$ gives $C=m(J-u-u^{-1})$.
Now $s(J-u-u^{-1})=(1-su)(1-s/u)+x_0^{-2}$. The substitution
$(X,Y,Z)=(-su,-s/u,x_0^{-2})$ preserves Haar probability measure
since it is a translation of a surjective torus homomorphism
(the exponent matrix has determinant $\pm4$). The two evaluations are due to
Brunault \cite[Theorem~3]{Brunault} and Smyth \cite[Example~5]{Smyth},
respectively.
\end{example}

\vspace{.5cm}
\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.0 pro and ChatGPT 6.2 Astra to explore proof arguments
and revise the exposition. That author takes full responsibility for the mathematical content.

\end{document}